\documentclass[11pt,a4paper]{article}
\pdftrailerid{}
\usepackage[hmargin=24.5mm,top=25mm,bottom=25mm,headheight=15pt,headsep=9mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newpxtext,newpxmath}
\usepackage[OT1,T1]{fontenc}
\usepackage{mweights}
\makeatletter
\def\SourceSansPro@scale{.965}
\def\bfseries@sf{b}
\def\mdseries@sf{m}
\makeatother

\usepackage[scaled=.965]{inconsolata}
\usepackage{microtype,booktabs,array,tabularx,needspace}
\usepackage{tikz,fancyhdr,titlesec,enumitem}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{HTML}{18384D}
\definecolor{sea}{HTML}{00665F}
\definecolor{ice}{HTML}{E9F4F2}
\definecolor{soft}{HTML}{526E7D}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={A strict 149/200 bound for domination in Cartesian products of graphs},
pdfauthor={Ke Yu},pdfsubject={A computer-assisted proof with Lean 4 certificates},
pdfkeywords={domination, Cartesian products, Vizing's conjecture, Lean 4, certificates}}
\fancypagestyle{start}{\fancyhead{}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\thesection}{.74em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{sea}}{\thesubsection}{.74em}{}
\titlespacing*{\section}{0pt}{2.0ex plus .9ex minus .2ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .65ex minus .2ex}{.7ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\cart}{\mathbin{\square}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\modu}[1]{\texttt{#1}}
\newcommand{\formal}[1]{\par\nobreak\smallskip{\small\color{soft}\sffamily\raggedright
\noindent\textbf{Lean guide.}\enspace#1\par}}

\setlist{topsep=4pt,itemsep=2pt,parsep=1pt}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{start}
\noindent{\small\sffamily\bfseries\color{sea}COMBINATORICS\quad / \quad PREPRINT V2\hfill 16 DECEMBER 2026}
\par\vspace{5pt}
\noindent{\color{sea}\rule{\linewidth}{.8pt}}
\par\vspace{12pt}
\noindent{\sffamily\bfseries\color{ink}\fontsize{24}{28}\selectfont
A strict \(149/200\) bound for domination\\[2pt]in Cartesian products of graphs\par}
\vspace{10pt}
\noindent{\sffamily\large Ke Yu\hfill{\small\color{soft}Paper and Lean proof\quad
\href{https://doi.org/10.5281/zenodo.25296489}{doi:10.5281/zenodo.25296489}}}\par
\vspace{14pt}
\begingroup\small
\noindent\textbf{\textcolor{sea}{\sffamily Abstract.}}
For all nonempty finite simple graphs \(G,H\) we prove
\(\gamma(G\cart H)>(149/200)\gamma(G)\gamma(H)\), where \(\gamma\)
is the domination number. We first reduce a hypothetical counterexample
to one of exact density with a uniform bound on every row and column.
An extremal covering problem in each factor then supplies a set whose
auxiliary components are factor-critical. We sample these components in
three ways, retaining the same underlying placement and the same local
packings. A second count tracks when two different witnesses exclude the
same part of a partition. These counts give necessary linear inequalities
in 215 nonnegative coordinates. We exclude the resulting parameter regions
by finite certificates with integer multipliers. The proof includes a Lean 4
formalization and integer certificates, available at
\href{https://doi.org/10.5281/zenodo.25296489}{doi:10.5281/zenodo.25296489}.
\par\endgroup
\vspace{5pt}
\section{Introduction}\label{intro}
A set of vertices dominates a graph if every vertex belongs to the set or has
a neighbor in it. Write \(\gamma(F)\) for the smallest size of such a set.
In \(G\cart H\) one moves along an edge in one coordinate while keeping
the other coordinate fixed. Vizing's conjecture \cite{vizing} asks whether
\(\gamma(G\cart H)\ge\gamma(G)\gamma(H)\). We prove the following
approximation for arbitrary factors.

\begin{theorem}\label{main}
Let \(G,H\) be finite undirected simple graphs, each with at least one
vertex. Then
\[
 \boxed{\displaystyle\quad
 \gamma(G\cart H)>\frac{149}{200}\,\gamma(G)\gamma(H)
 =0.745\,\gamma(G)\gamma(H).\quad}
\]
\end{theorem}

There is no connectedness, degree or order restriction. For \(k=\gamma(G)\)
and \(l=\gamma(H)\) the integer consequence is
\(\gamma(G\cart H)\ge \lfloor149kl/200\rfloor+1\). The distinction from
a weak inequality matters, for instance, when \(k=10\) and \(l=20\).
The product then requires at least 150 vertices in a dominating set. If a factor is empty the
strict inequality fails since both sides are zero.

Clark and Suen \cite{cs} obtained the factor \(1/2\). Steiner
\cite{steiner} proved the factor \((5+\sqrt{73})/24\), and Aliabadi
and Krop \cite{ak} proved \(2/3\). Uyar \cite{uyar} reported \(1397/2000\).
Our proof builds on the covering defects, partitions, reservations and
rational certificates of Wu and Peng \cite{wp}, who reported a strict
factor of \(1401/2000\) in version 1.1.0. Their version 3.2.0
\cite{wpnew} reports \(73/100\) with strict inequality. The increase
from that bound is \(149/200-73/100=3/200\). We use none of the
earlier numerical bounds as a hypothesis. The full conjecture
remains open.

\subsection{How the proof works}
A dominating set \(D\) is a set of marked cells in a rectangular array.
A cell with no mark close enough in its row needs a mark in its column.
The difficulty is that the same mark may account for many such demands.
Two distinct kinds of repetition are useful. Several marks can project
to a single vertex, and several local packings can contain the same
vertex. We keep separate counts of both effects.

The proof proceeds in three stages.
\begin{enumerate}[leftmargin=1.8em]
\item \textbf{Normalize the array.} Section~\ref{norm} preserves the
possibility of a counterexample while making its density exact and its
individual lines light. This step can change both graphs. All subsequent
choices are made on the resulting graphs.
\item \textbf{Keep the graph choices coupled.}
Sections~\ref{extremal}--\ref{coupling} turn a single placement into
simultaneous inequalities. The extremal parameter measures the cost
of covering arbitrary target sets. Its smallest maximizer admits several
sampling rules. Each rule has separate partition statistics but all use the
same vertex counts. Two different ways of certifying that a part is
covered give a further constraint on repeated memberships.
\item \textbf{Exclude the parameters.}
Sections~\ref{certificate}--\ref{examples} give the finite proof.
A nonnegative combination of inequalities either contradicts the
positivity of \(kl\) or improves a bound on an extremal parameter.
Bisection changes the interval of possible packing ratios. No graph is
enumerated and no bound on its order enters the check.
\end{enumerate}

\noindent\textbf{Scope of the written proof.}
The text develops the combinatorial argument, gives representative
derivations of the linear inequalities and proves the certificate rules.
The proof of Theorem~\ref{main} depends on the formal derivations of
the full system in Section~\ref{coordinates} and on the integer
certificates in Section~\ref{examples}. Both are part of the
\href{https://zenodo.org/records/25296489}{companion archive}.
Section~\ref{verification} and Appendix~\ref{statements} identify
the precise statements and files.

\subsection{Conventions}
Write \(N_F(x)\) for the open neighborhood and
\(N_F[x]=N_F(x)\cup\{x\}\). For a set \(A\), put
\(N_F[A]=\bigcup_{x\in A}N_F[x]\). A set \(A\) covers a target set
\(S\) when \(S\subseteq N_F[A]\). The minimum size of such a cover is
\(\gamma_F(S)\). Its vertices can be chosen anywhere in \(F\).
Thus \(\gamma_F(\varnothing)=0\) and \(\gamma_F(V(F))=\gamma(F)\).
Throughout the proof
\[
 d=\frac{149}{200},\qquad t=3d-2=\frac{47}{200}.
\]
In particular all interval tests below use rational endpoints.
\section{A finite normalization with two load bounds}\label{norm}
Suppose that Theorem~\ref{main} fails. We show that one can enforce
both a total size and a bound on every line of the array. The bound on a
line is expressed in terms of the domination number of the opposite
factor, regardless of how many vertices it has.

\begin{lemma}\label{normal}
If there is a counterexample, there are nonempty finite graphs \(G,H\)
and a dominating set \(D\subseteq V(G)\times V(H)\) with
\(k=\gamma(G)\), \(l=\gamma(H)\) satisfying
\begin{equation*}\tag{N}\label{ready}
 |D|=dkl,\qquad
 |D\cap(\{x\}\times V(H))|\le dl,\qquad
 |D\cap(V(G)\times\{y\})|\le dk
\end{equation*}
for every \(x,y\).
\end{lemma}

\begin{proof}
\emph{Deleting a line.}
Begin with any dominating set of size at most \(dkl\). Allow a rectangular
target \(X\times Y\), with \(k=\gamma_G(X)\), \(l=\gamma_H(Y)\)
during this part of the proof. Initially both targets are full. If equality
holds and the two load bounds hold, we are done. Otherwise, if equality
holds and a row \(x\) has more than \(dl\) marks, remove that row of marks
and replace \(X\) by \(X\setminus N_G[x]\). The remaining marks cover
the smaller rectangle. Its new covering number \(k'\) is at least \(k-1\),
since adding \(x\) to a cover recovers the original target. The new size is
strictly less than \(d(k-1)l\le dk'l\). Use the transposed operation for
an overloaded column.

Once the size inequality is strict, a deletion preserves strictness even
when the line has load exactly at its bound. From this point on,
delete any row or column meeting or exceeding its current bound.
Both target covering numbers remain positive. Each deletion removes
a mark. Thus the process ends with
a rectangle with a placement \(D_0\) of size \(m_0\) satisfying
\begin{equation*}\tag{T}\label{thin}
 200m_0+1\le149kl,\qquad 200a_x+1\le149l,\qquad
 200b_y+1\le149k ,
\end{equation*}
where \(a_x,b_y\) are its row and column loads. Positions of marks
outside the target are allowed.

\emph{Restoring full graphs.}
Set \(A=201|V(G)|+200\), \(B=201|V(H)|+200\) and
\(m=40000(A+B+1)\). Take \(m\) disjoint copies of \(G\). Adjoin
200 mutually nonadjacent cliques, with each clique indexed by
\(\{1,\ldots,m\}\times(V(G)\cup\{\star\})\). Join each new
vertex with an ordinary label to all old vertices outside the
union of the \(m\) copies of \(X\). A vertex with label \(\star\)
has no neighbors outside its clique. Define \(H'\) in the same way
from \(H,Y\), and denote the first graph by \(G'\). Then
\[
 |V(G')|=mA,\quad |V(H')|=mB,\quad
 K=\gamma(G')=mk+200,\quad L=\gamma(H')=ml+200 .
\]
Indeed, the old targets in each copy require at least \(k\) vertices
of that copy. Each clique requires a member of its own to cover its
special vertices. Covers of the targets and one ordinary member per
clique suffice. The argument for \(H'\) is identical.

Each vertex now has a copy index, including the vertices in the
cliques. Place \(D_0\) in each pair of old copies. In every row put
a mark in each of the 200 new cliques of \(H'\), using a fixed
ordinary label and the copy index of the row. Make the transposed
additions in every column. This covers every cell with a new or an
old nontarget coordinate. The copied placements cover the remaining
cells. The total size is at most
\[
 m^2m_0+200m(A+B)\le dKL,
\]
by \eqref{thin} and \(m\ge40000(A+B)\).
An old row of original load \(a_x\) now has at most \(ma_x+200+B\)
marks, since only \(B\) columns have any given copy index. For a new
row use \(a_x=0\). As \(m\ge40000+200B\), \eqref{thin} gives
\[
 200(ma_x+200+B)\le149ml-m+40000+200B\le149L.
\]
The column estimate follows by symmetry.

\emph{Filling to equality.}
Both \(K,L\) are multiples of 200, and \(mA\ge2K\), \(mB\ge2L\).
As long as the size is less than \(dKL\), fewer than \(K\) rows and
fewer than \(L\) columns are at their respective capacities. Take any
unsaturated row. It has at most \(dL<L\) marks and there are more
than \(L\) unsaturated columns. Add one missing mark at such an
intersection. Both capacities are integers, so the operation respects
them. Repeating reaches equality and preserves domination.
\end{proof}

\formal{The deletion is \modu{Mid.ready\_or\_thin} in \modu{MidRectangle}.
The copies and placements are in \modu{MidExpand}, \modu{MidPlacements}
and \modu{MidPlaceCover}. The final assertion is \modu{Mid.normalize}
in \modu{MidNormalize}.}

We henceforth fix a triple \(G,H,D\) satisfying \eqref{ready} and use
\(k,l\) for its domination numbers. The argument will exclude every
such triple. Minimality of this particular \(D\) is never assumed.
\section{An extremal parameter for covers}\label{extremal}
A \(j\)-limited set meets every closed neighborhood in at most \(j\)
vertices. A packing is a 1-limited set, equivalently a set with
pairwise disjoint closed neighborhoods. Its maximum size \(\rho(F)\)
is at most \(\gamma(F)\), since a dominating set must meet all those
neighborhoods. Use the defect of \cite[Lemma~2.2]{wp} and define
\[
 \delta_F(S)=|S|+\rho(F)-2\gamma_F(S),\qquad
 \Psi(F)=\max_{S\subseteq V(F)}\{6\gamma_F(S)-2|S|-3\rho(F)\}.
\]
The maximand equals \(|S|-3\delta_F(S)\). Join distinct members of \(S\) in an
auxiliary graph if they have a common closed-neighborhood dominator in \(F\). A
maximal matching leaves a packing exposed. Covering matched pairs and exposed
singletons shows \(\delta_F(S)\ge0\). A maximum packing has zero defect, so
\(\Psi(F)\ge\rho(F)\).

\begin{lemma}\label{odd}
Let \(U\) have minimum cardinality among the sets attaining \(\Psi(F)\).
Then \(U\) is 2-limited. In its auxiliary graph \(\mathcal Q\), each
component has odd order and has a perfect matching after the deletion
of any prescribed vertex.
\end{lemma}
\begin{proof}
If three members share a dominator, removing the three decreases the cover number by
at most one. The displayed maximand then cannot decrease, contradicting minimality.
Thus \(U\) is 2-limited. For every subset \(S\subseteq U\) with auxiliary graph
\(\mathcal Q[S]\),
\[
 \gamma_F(S)=|S|-\nu(\mathcal Q[S]),
\]
where \(\nu\) denotes maximum matching size. A matching gives the upper bound.
Conversely assign each target to one of the covering vertices. Each nonempty fiber
consists of one or two targets, and the two-element fibers form a matching. If some
vertex were covered by every maximum matching of \(\mathcal Q=\mathcal Q[U]\),
deleting it would decrease \(\nu\) by exactly one. Its deletion would leave the
covering number unchanged and increase the maximand by two. Every vertex can
therefore be exposed by some maximum matching.

This is the hypothesis of Gallai's lemma on factor-critical graphs. We include the argument.
Restrict to one connected component. Restrictions of maximum matchings are maximum
there. If two or more vertices can be exposed simultaneously, choose a maximum
matching \(M\) and an exposed pair \(x,y\) minimizing their distance over all such
choices. This distance is at least two. Let \(z\) follow \(x\) on a shortest path to
\(y\). It is matched by \(M\). Take a maximum matching \(M'\) exposing \(z\). The
component of \(M\triangle M'\) from \(z\) is a path starting with an \(M\)-edge. If
it also ended with an \(M\)-edge it would augment \(M'\). Thus the other end is
exposed by \(M\), and switching along the path preserves the size of \(M\), exposing
\(z\) while covering just one previously exposed vertex. If that vertex is \(y\),
the new matching exposes adjacent \(x,z\). Otherwise it exposes the closer pair
\(z,y\). Both are impossible. Thus each component has exactly one exposed vertex in
a maximum matching and that vertex can be prescribed. This includes the one-vertex
component with the empty matching after deletion.
\end{proof}

Let \(b\) be the number of components of \(\mathcal Q\). Each has odd order. Choosing one vertex per
component gives a packing. Hence
\[
 b\le\rho(F),\qquad \nu(\mathcal Q)=(|U|-b)/2,\qquad
 \Psi(F)=|U|-3(\rho(F)-b). \tag{1}
\]
For every target \(S\), if \(\Psi(F)\le L\gamma(F)\) then rearrangement gives
\[
 |S|\le L\gamma(F)+3\delta_F(S),\qquad
 \gamma_F(S)\le |S|/3+\rho(F)/2+L\gamma(F)/6. \tag{2}
\]
No bound on the cardinality of an arbitrary 2-limited set by \(L\gamma(F)\) is used.

For \(S=\varnothing\) we have \(\gamma_F(S)=0\) and
\(\delta_F(S)=\rho(F)\).

\paragraph{Why the size qualification matters.}
In \(C_4\) we have \(\rho=1,\ \gamma=2\). A singleton and the entire
cycle both give objective value one. Any two vertices share a dominator,
and any three constitute a closed neighborhood. Neither size improves
on one. The entire cycle fails to be 2-limited. Conversely, in \(K_2\)
we have \(\Psi=1\) although the entire two-vertex set is 2-limited.
In the arguments below (2) applies directly to each remaining target.

The same smallest-maximizer argument works if the maximization
is restricted to \(S\subseteq T\) for a fixed target \(T\).
The subtracted quantity \(3\rho(F)\) still refers to the whole
graph. The resulting maximum may be negative. In particular the
argument does not replace the ambient graph by \(F[T]\).

\formal{See \modu{Psi} for \modu{merit} and \modu{Best}, and
\modu{Odd} for \modu{extremal\_decomposition}, including the
version for a restricted target.}
\Needspace{7\baselineskip}
\section{Layers and partitions}\label{layers}
\subsection{One dominating set and two directions}
For the normalized placement from Lemma~\ref{normal} put
\[
 \begin{gathered}
 k=\gamma(G),\quad l=\gamma(H),\quad u=\rho(G),\quad v=\rho(H),\quad n=kl,\\
 p=u/k,\quad q=v/l,\quad w=pq=uv/n,\qquad |D|=dn,\\
 \mathcal B_H=t+p-q,\qquad \mathcal B_G=t+q-p .
 \end{gathered}
\]
The row at \(g\) has column set \(T_g=\{h:(g,h)\in D\}\) of size
\(y_g\). The column at \(h\) has row set \(A_h=\{g:(g,h)\in D\}\)
of size \(x_h\). Extend \(x,y\) by addition to sets. Write
\((a)_+=\max(a,0)\). Transposition exchanges \(G,H\), \(g,h\),
\(k,l\), \(u,v\), \(p,q\), \(y,x\), all directional statistics and
the indices of the block matrix. Every directional assertion includes
its transpose unless specified otherwise.

We will work on a closed box
\[
 P\times Q=[p_0,p_1]\times[q_0,q_1]\subseteq[0,1)^2.
\]
The bounds are to hold for every realization with \((p,q)\) in this
box. At the start of an update the two input constants satisfy
\[
 \Psi(G)\le kL,\qquad \Psi(H)\le lH_0 .
\]
We call these upper bounds ceilings. They may be improved while the box stays fixed. Transposition interchanges
\(P,Q\), including both endpoints, and \(L,H_0\).

When no box is specified, one may take the actual values as
endpoints and write \(\psi_G=\Psi(G)/k\), \(\psi_H=\Psi(H)/l\)
for the true parameters. The reservation argument below shows that the two packing ratios
\(p,q\) are strictly less than one. It does not require a box.

\subsection{Clean packings at every vertex}
The block at a vertex is its closed neighborhood, and the open shell
is its open neighborhood. A shell witness is a point of \(D\) in the
open shell with the specified opposite coordinate. For a row define
\[
 \begin{gathered}
 E_g=y(N_G[g])-l,\quad J_g=E_g+y_g-l+v,\quad S_g=E_g+J_g,\\
 \xi_g=y(N_G[g])-\left|\bigcup_{x\in N_G[g]}T_x\right|.
 \end{gathered}
\]
Let \(U_g=V(H)\setminus N_H[T_g]\), \(b_g'=y(N_G(g))\), \(\mu_g=b_g'-|U_g|\). By
domination \(U_g\) is contained in \(B'=(\bigcup_{x\in N_G(g)}T_x)\setminus T_g\),
of size \(b_g'-\xi_g\). Since \(l-y_g\le\gamma_H(U_g)\), we obtain
\[
 0\le\xi_g\le\mu_g\le E_g,\quad
 J_g=\mu_g+\delta_H(U_g)+2(y_g+\gamma_H(U_g)-l).
\]
We apply the construction of \cite[Lemma~3.3]{wp} to a single block.
In \(H[B']\) cover each nontrivial component using the smaller color class of a
spanning tree. Among isolated vertices belonging to \(U_g\) match pairs with common
dominators in \(H\) maximally. The exposed set \(R_g^*\) is a packing in \(H\).
These covers cost at most \((|B'|+|R_g^*|)/2\), giving \(v-|R_g^*|+\xi_g\le J_g\).
Every member \(h\) lies outside \(N_H[T_g]\), has an open-shell witness and has no
neighboring column occupied over \(N_G[g]\). Consequently \(A_h\) dominates
\(N_G[g]\). This uses a single block. Fix such choices at all vertices
in both graphs, writing \(R_h\) for the transposed packing. All choices use the same
\(D\).

In particular, the construction needs no membership of \(g\) in a
maximum packing. For columns we use
\[
 \begin{gathered}
 U_h=V(G)\setminus N_G[A_h],\quad E_h=x(N_H[h])-k,\quad
 J_h=E_h+x_h-k+u,\quad S_h=E_h+J_h,\\
 \mu_h=x(N_H(h))-|U_h|,\qquad
 \xi_h=x(N_H[h])-\left|\bigcup_{a\in N_H[h]}A_a\right|.
 \end{gathered}
\]
The packing \(R_h\subseteq U_h\) satisfies \(u-|R_h|+\xi_h\le J_h\).
For \(g\in R_h\) there is a point of row \(g\) in the open shell
\(N_H(h)\). No neighbor of \(g\) has a point over \(N_H[h]\), and
\(T_g\) covers \(N_H[h]\).

\subsection{Arbitrary centers}\label{partition}
We use the identity and replacement argument of
\cite[Lemma~2.3]{wp} with the factors exchanged.
For arbitrary \(C\subseteq V(G)\) put \(r=|C|/k,\ Y=y(C)/n,\ E(C)=\sum_C E_g/n\),
and similarly for \(J,S\). Let \(W_C=V(G)\setminus N_G[C]\). Choose a minimum cover
of \(W_C\) by \(b_C=\gamma_G(W_C)\) vertices \(z_i\) and assign each member of \(W_C\) to a
covering vertex, forming parts \(\pi_i\subseteq N_G[z_i]\). Put
\(\Delta=|C|+b_C-k\ge0,\eta_C=\Delta/k\), and
\[
 X_i=\bigcup_{g\in\pi_i}T_g,\qquad F_i=V(H)\setminus N_H[X_i].
\]
In column \(h\) count points over \(C,N_G[C]\setminus C,W_C\) by \(a_h,b_h,w_h\)
respectively. Let \(m_h,c_h\) count the indices with \(h\in F_i,X_i\), respectively.
Define
\[
 K_h=x_h-a_h-m_h,\quad L_h=w_h-c_h,\quad
 (K,\ell,V)=n^{-1}\left(\sum K_h,\sum L_h,\sum_i\delta_H(F_i)\right).
\]
We have \(c_h\le w_h,\ m_h+c_h\le b_C\). For \(h\in F_i\) there is no point on
\(\pi_i\times N_H[h]\), so \(A_h\setminus C\) covers \(\pi_i\). Replacing the
corresponding \(m_h\) cover vertices gives \(K_h\ge0\) by minimality. If
\(Q_h\subseteq C\setminus A_h\) and \(A_h\) covers \(N_G[Q_h]\), then
\(A_h\cup(C\setminus(A_h\cup Q_h))\cup\{z_i:h\notin F_i\}\)
dominates \(G\) at cost at most \(k+\Delta+K_h-|Q_h|\). Therefore \(K_h\ge(|Q_h|-\Delta)_+\).

Write
\[
 \Omega=\sum_x(|N_G[x]\cap C|-1)_+y_x/n,\qquad
 Z=t+q-r+2\Omega-S(C).
\]
Counting block multiplicities and using (2) gives
\[
 \begin{aligned}
 Z&=K+2\ell+V+(2-q)\eta_C+2\sum_i(|X_i|+\gamma_H(F_i)-l)/n\\
 &\ge K+2\ell+V+(2-q)\eta_C,\\
 d-Y-(1-r)H_0&\le K+3V+\eta_C H_0. \end{aligned}\tag{3}
\]
Indeed,
\[
 \begin{aligned}
 n(E(C)+r)&=\sum_h(a_h+b_h)+n\Omega,\\
 n(J(C)+(2-q)r)&=\sum_h(2a_h+b_h)+n\Omega,\\
 n(K+2\ell+V)+2\sum_i(|X_i|+\gamma_H(F_i)-l)
 &=\sum_h(b_h+3w_h)-b_C(2l-v).
 \end{aligned}
\]
Each \(X_i\) together with a cover of \(F_i\) dominates \(H\), so
the omitted excesses are nonnegative. Applying (2) to every \(F_i\)
gives \(\sum_i|F_i|/n=d-Y-K\le(b_C/k)H_0+3V\). We count each part
separately even when the failure sets intersect. This uses
\(b_C/k=1-r+\eta_C\ge0\) even for \(r>1\). With no parts use empty
sums. By definition
\[
 t+q=qr+2E(C)+Y-2\Omega+Z. \tag{4}
\]

\subsection{Reservation}
We recall the reservation count of Wu and Peng \cite[Lemma~3.1]{wp}. For each center \(g\) in a maximum packing of \(G\),
reserve all points in its row and one shell witness for each
vertex of a maximal independent set in \(H[U_g]\). The reserved columns in each
block dominate \(H\), hence at least \(ul\) points are reserved. For a fixed \(h\)
project unreserved points over \(N_H[h]\) onto \(G\). Add one representative per
block, the witness row if \(h\) lies in the chosen independent set and the center
otherwise. In the former case no other reservation can serve at column \(h\) in that
block, by avoidance and independence. In the latter case a serving shell witness
acts from another column in its own row adjacent to the center. The projection with
the added representatives dominates \(G\), so at least \(k-u\) unreserved points
occur there. Summing over a maximum packing in \(H\) yields \(d\ge p+q-w\), and the
same count avoids the rectangle outside both block unions. Summing instead over an
\(i\)-limited set in \(H\) counts each unreserved point at most \(i\) times. Its
size is at most \(il(d-p)/(1-p)\) if \(p<1\). Either ratio equal to 1 already forces
\(d\ge1\).

There is a useful weighted version. Give the singleton components of a
smallest maximizer weight one per vertex, and all other vertices of the
maximizer weight \(1/2\). Use weight zero off the maximizer. The total
in any closed neighborhood is at most one. If there are \(b\) components,
the total weight is at least \((|U|+3b)/4\), since each nonsingleton
has order at least three. By (1) this is \((3\rho(F)+\Psi(F))/4\).
Summing the unreserved-point estimate with these weights in \(H\)
and then in \(G\) gives, with \(a=3p+\psi_G,\ b'=3q+\psi_H\),
\[
 (1-p)b'\le4(d-p),\qquad (1-q)a\le4(d-q).
\]
In particular \(a,b'\le4d<3\).

\subsection{Line estimates and a selectable subfamily}\label{local}
For a row \(g\), normalize its three statistics by
\(\alpha_g=y_g/l,\ j_g=J_g/l,\ e_g=E_g/l\).
The identity for \(J_g\) gives \(\delta_H(U_g)\le J_g-\mu_g\)
and \(|U_g|=(2-q)l+J_g-2y_g-\mu_g\). Applying (2) yields
\[
 y_g+J_g\ge [1-(q+H_0)/2]l+\mu_g .
 \tag{5}
\]
For a column \(h\), call \((c,s)\) a valid pair if \(c,s\ge0\)
and \(S_h+c x_h\ge sk\) holds for all columns. For instance
\((3,3-2p-\psi_G)\) is valid. Indeed
\(S_h+3x_h=2(J_h+x_h)+(1-p)k\), so (5) transposed suffices.
The second entry is nonnegative by the weighted estimate.
More choices are given in Section~\ref{charges}.
For any valid pair \((c,s)\), keep the partition constructed from \(C\) for every \(C'\subseteq C\). Define \(r'=|C'|/k,\quad
z'=\sum_{g\in C'}(v-|R_g^*|)/n\), \(Q_h=\{g\in C':h\in R_g^*\}\), \(t'_h=|Q_h|\).
The clean properties verify the replacement hypotheses, giving \((t'_h-\Delta)_+\le
K_h\). Summing the transposed first bound of (3) on the packings \(R_g^*\), with no
overlap within a packing, gives
\[
 r'\mathcal B_H+z'\ge \sum_h t'_h S_h/(nk)
 \ge s(qr'-z'-K)-cd\eta_C .
\]
The first inequality sums one bound per \(g\in C'\) and divides by \(k\). The second
uses \(\sum_h t'_h/n=qr'-z'\), the column pair on the first \(\min(t'_h,\Delta)\)
memberships and nonnegativity of \(S_h\) on the rest. The mass loss is at most
\(c\Delta\sum_h x_h/(nk)=cd\eta_C\). Hence
\[
 [(1+s)q-t-p]r'-(1+s)z'\le sK+cd\eta_C,\qquad z'\le J(C'). \tag{6}
\]
The vertexwise bound \(v-|R_g^*|\le J_g\) holds separately for every selected center.

Let \(N=(1+s)q_0-t-p_1\). For \(\beta\ge0\) satisfying \(\beta s\le2/3,\ \beta
cd\le2-q_1-H_0/3\), add one third of the last inequality in (3) to \(\beta\) times
(6). The coefficient vector on \(K,\ell,V,\eta_C\) is
\[
 (1/3+\beta s,\ 0,\ 1,\ H_0/3+\beta cd)\le(1,2,1,2-q).
\]
The same \(Z\) therefore satisfies
\[
 Z\ge[d-Y-(1-r)H_0]/3+\beta[Nr'-(1+s)z']. \tag{7}
\]
Only \(r'\ge0\) was needed in replacing the two ratios in \(N\). In particular there
is no assumption that distinct clean packings avoid one another. We may choose a
partition for each outcome \(C\) and then choose \(C'\) conditionally on it. If no
column pair is used, the first term alone follows whenever \(H_0/3\le 2-q_1\).
\section{A finite set of starting rectangles}\label{range}
Exchange the factors if necessary so that \(q\le p\).
To see how the graph argument restricts the computation, we give
direct estimates at the density \(d\). The formalization proves some
stronger intermediate bounds. Both routes give exactly the same list of
starting rectangles.

\begin{proposition}\label{limits}
A normalized counterexample in this orientation satisfies
\begin{gather}
 0<q\le p,\qquad 3/80<p<9/16,\qquad p+q<1,\tag{8}\label{window}\\
 p-q\le t,\qquad p+q-pq\le d,\qquad
 p(2-d-q)\le t+q . \tag{9}\label{window2}
\end{gather}
\end{proposition}

\begin{proof}
The packing ratios are positive. Reservation gives the middle inequality
of \eqref{window2}. Since \(p+q-pq\ge p+q-(p+q)^2/4\), the sum \(p+q\)
must be less than one. Take a maximum packing for \(C\) in (3).
Then \(r=p,\ \Omega=0\), so \(S(C)\le t+q-p\), giving the first
inequality of \eqref{window2}. Since
\[
 S_g/l=1-q-\alpha_g+2j_g\ge1-q-d+2j_g ,
\]
we also obtain the last one. This is where the individual load bound
saves entire rectangles.

\emph{The upper endpoint.}
Write \(a=3p+\psi_G,\ b=3q+\psi_H\) and \(\epsilon=8d-6=-1/25\).
For the same packing \(C\) take \(C'=C\) in (7), with exact endpoints,
\(H_0=\psi_H\), \(s=3-2p-\psi_G\), \(c=3\), and
\(\beta=2/[3(1+s)]\). Suppose \(p\ge9/16\).
This choice is valid since \(a,b<3\), \(1+s=4+p-a>1+p\), and
\(\beta cd=2d/(1+s)<1<2-b/3\).
Substitute \(Y=(1-q)p+J(C)-E(C)\) and \(z'\le J(C)\).
After cancellation of \(2J(C)\) and dropping \(4E(C)\ge0\), we get
\[
 \left(2+q+\psi_H+3\beta[(1+s)q-t-p]\right)p
       \le\epsilon+b .
\]
Using the weighted reservation bounds from Section~\ref{layers},
\[
 2p\left(1-\frac{p+t}{4+p-a}\right)
       \le\epsilon+(1-p)b\le\epsilon+4(d-p)\le\frac{69}{100}.
\]
But \(q\ge p-t\) gives \(4+p-a\ge p+4(1-d)/(1-p+t)\). The function
\[
 f(x)=\frac{x+t}{x+4(1-d)/(1-x+t)}
\]
is decreasing on \([9/16,1]\). Its derivative has the sign of
\(4(1-d)(1-2x)-t(1-x+t)^2\). Hence the fraction on the left
is at most \(f(9/16)=85811/223725<77/200\). The left side is
therefore greater than \(1107/1600>69/100\), a contradiction.

\emph{The lower endpoint.}
Suppose \(p,q\le3/80\). Put
\[
 A_G=\epsilon+3q+\psi_H,\quad A_H=\epsilon+3p+\psi_G,\qquad
 R=2\epsilon+3(p+q),\qquad \sigma=\psi_G+\psi_H .
\]
For any centers \(C\subseteq V(G)\), use (7) with \(\beta=0\) in (4).
With \(B_g=y(N_G[g])/l=2-q+j_g-\alpha_g\), the result has two
equivalent expressions
\begin{align}
 A_G/3 &\ge k^{-1}\sum_{g\in C}
        (2-q+\psi_H/3+2j_g-4\alpha_g/3)-2\Omega \notag\\
 &=2y(N_G[C])/n-(2-q-\psi_H/3)r+2Y/3 . \tag{10}\label{basiccost}
\end{align}
We explain the two sampling estimates needed here. All averages are
over finite choices.

First let \(U\) be the smallest maximizer in \(G\). In \(G[U]\) each
vertex is isolated or belongs to a single edge. Select each isolated
vertex with probability \(5/6\), and one endpoint of each edge
uniformly, independently across the choices. For a vertex with
selection probability \(\theta\), set \(\lambda=\theta^2\). A pair
not on the same edge is selected with probability at most the mean
of its two \(\lambda\)'s. For an isolated vertex the mass of rows
meeting it and another target is at most \(B_g-\alpha_g\).
For an edge \(gf\) the two rows \(g,f\) occur in both neighborhoods,
and the endpoints are never selected together. The sum of the two
masses available for other overlaps is therefore at most
\(B_g+B_f-2(\alpha_g+\alpha_f)\).
Since \(U\) is 2-limited, these estimates bound every contribution
to \(2\Omega\). In the first line of \eqref{basiccost} the expected
contribution per vertex, before division by \(k\), is at least
\[
 (\theta-\lambda)(2-q)+\theta\psi_H/3+
 (2\theta-\lambda)j_g+(\chi\lambda-4\theta/3)\alpha_g ,
 \qquad
 \chi=\begin{cases}2&\text{isolated},\\3&\text{endpoint}.\end{cases}
\]
For an edge the bound is understood after addition over its endpoints.
In both cases \(0\le\chi\lambda-4\theta/3\le2\theta-\lambda\).
By (5) the lower bounds simplify to
\(5/9-5q/18+5\psi_H/36\) and \(7/12-7q/24+\psi_H/8\),
respectively. Both are at least \(13/24\).
Since \(|U|\ge k\psi_G\), we get \(13\psi_G/8\le A_G\).
Adding the transposed inequality gives
\[
 R\le29/200,\qquad \sigma\le 8R/5\le29/125 .
\]

Next let \(S\) be any 3-limited set of size \(kz\) in \(G\).
Retain each vertex independently with probability \(1/3\).
A row seeing \(i\le3\) vertices is hit with probability
\(1-(2/3)^i\ge19i/81\). By (5),
\(B_g\ge3-b/2-2\alpha_g\).
Taking expectations in the second line of \eqref{basiccost} gives
\[
 A_G/3\ge \frac{31-10b}{81}z
        -\frac{58}{81}\big(y(S)/n-z/2\big) .
\]
Here \(b\le9/80+29/125<2/5\), so the coefficient of \(z\)
is at least \(1/3\).

Use the partition with \(C=\varnothing\) in each graph.
Write \(Z_G^0=K+\ell\) for the partition of \(G\), and \(Z_H^0\)
for its transpose. Since \(m_h+c_h\le k\), the definitions give
\(2x_h\le k+K_h+L_h\). Transposing and summing gives
\(y(S)/n-z/2\le Z_H^0/2\). Thus the largest normalized size
\(M_G\) of a 3-limited set is at most \(A_G+(29/27)Z_H^0\).

In each failure set \(F_i\) of the empty-center partition of \(G\),
remove groups of four with a common dominator until the remainder is
3-limited. Cover the remainder by (2). This costs at most
\(|F_i|/4+lM_H/12+l\psi_H/6+v/2\) in all.
There are \(k\) parts, \(\sum_i|X_i|/n=d-\ell\) and
\(\sum_i|F_i|/n=d-K\). Sum the inequalities
\(l\le |X_i|+\gamma_H(F_i)\), and add the transpose. For
\(Z^0=Z_G^0+Z_H^0\ge0\) it follows that
\[
 \frac1{10}+\frac{Z^0}{4}
 \le 2-\frac{5d}{2}-\frac{p+q}{2}+\frac{Z^0}{4}
 \le \frac{\sigma}{6}+\frac{R+\sigma}{12}+\frac{29}{324}Z^0
 <\frac1{10}+\frac{Z^0}{4}.
\]
This contradiction completes the proof.
\end{proof}

\formal{The stronger bounds \(1/20<p<554098/10^6\) used by
\modu{Mid.limits} follow from \modu{small\_placement} in \modu{Small}
and \modu{under\_focal} in \modu{FocalNat}. The last inequality of
\eqref{window2} is \modu{Mid.Ready.fence} in \modu{MidFence}.
The shorter endpoint calculations here are specific to \(d=149/200\).}

\subsection{The list checked in the proof}\label{grid}
Put \(i=\lfloor80p/3\rfloor\), \(j=\lfloor80q/3\rfloor\).
For the rest of the proof each cell is \emph{closed} on all sides.
For \((i,j)\in\{0,\ldots,15\}^2\), apply the three successive filters
in Table~\ref{filters}. The first two relax the initial inequalities
using the endpoints of the cells. The third uses \(p(2-d-q)\le t+q\)
at the lower endpoint for \(p\) and the upper endpoint for \(q\).
No filter tests the center of a cell.

\begin{table}[htbp]\centering
\caption{Initial filters, with counts after each intersection.}\label{filters}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{2.4cm}p{10.85cm}r@{}}
\toprule
Input & Conditions & Kept\\
\midrule
All cells & \(j\le i+1,\quad 15i\le15(j+1)+94,\quad
             240(i+j)\le4768+9ij\) & 107\\
First list & \(j\le i,\quad 0<i<15,\quad 3(i+j)<80\) & 89\\
Second list & \(3i\big(502-15(j+1)\big)\le80\big(94+15(j+1)\big)\) & 82\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.455cm,y=.455cm,font=\sffamily\footnotesize]
\draw[step=1,very thin,draw=ink!10] (0,0) grid (15,15);
\foreach \z in {0,1,...,14}{
 \node[text=soft] at (\z+.5,-.55) {\z};
 \node[text=soft] at (-.65,\z+.5) {\z};}
\node[text=ink] at (7.5,-1.48) {First packing interval \(i\)};
\node[rotate=90,text=ink] at (-1.6,7.5) {Second packing interval \(j\)};
\filldraw[draw=white,line width=.65pt,fill=sea!14] (1,0) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (1,1) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (2,0) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (2,1) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (2,2) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (3,0) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (3,1) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (3,2) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (3,3) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (4,0) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (4,1) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (4,2) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (4,3) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (4,4) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (5,0) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (5,1) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (5,2) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (5,3) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (5,4) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (5,5) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (6,1) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (6,2) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (6,3) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (6,4) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (6,5) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (6,6) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (7,1) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (7,2) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (7,3) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (7,4) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (7,5) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (7,6) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (7,7) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (8,2) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (8,3) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (8,4) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (8,5) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (8,6) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (8,7) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (8,8) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (9,3) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (9,4) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (9,5) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (9,6) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (9,7) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=ink] (9,8) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=ink] (9,9) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (10,4) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (10,5) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (10,6) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (10,7) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (10,8) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=ink] (10,9) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (10,10) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (11,5) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (11,6) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (11,7) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (11,8) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (11,9) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!83] (11,10) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (11,11) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (12,6) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (12,7) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (12,8) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (12,9) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (12,10) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (12,11) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (12,12) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (13,6) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (13,7) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (13,8) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (13,9) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (13,10) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (13,11) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!55] (13,12) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (13,13) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (14,7) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!14] (14,8) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (14,9) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (14,10) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (14,11) rectangle ++(1,1);
\filldraw[draw=white,line width=.65pt,fill=sea!31] (14,12) rectangle ++(1,1);
\draw[ink!60,line width=.4pt] (0,15)--(0,0)--(15,0);
\draw[white,line width=.75pt] (9.5,9.5) circle[radius=.125cm];
\begin{scope}[shift={(16.8,12.95)}]
\node[anchor=west,text=ink,font=\sffamily\bfseries\small] at (-.22,0) {Positive weights per cell};
\fill[sea!14] (0,-2.00) rectangle ++(.76,.76);
\node[anchor=west,text=ink] at (1,-1.62) {Below 1,000};
\fill[sea!31] (0,-3.37) rectangle ++(.76,.76);
\node[anchor=west,text=ink] at (1,-2.99) {1,000 to 9,999};
\fill[sea!55] (0,-4.74) rectangle ++(.76,.76);
\node[anchor=west,text=ink] at (1,-4.36) {10,000 to 99,999};
\fill[sea!83] (0,-6.11) rectangle ++(.76,.76);
\node[anchor=west,text=ink] at (1,-5.73) {100,000 to 999,999};
\fill[ink] (0,-7.48) rectangle ++(.76,.76);
\node[anchor=west,text=ink] at (1,-7.10) {At least 1,000,000};
\node[anchor=west,align=left,text=ink] at (-.2,-10.05)
 {The ring marks cell \((9,9)\).\\[3pt]It accounts for 1,500,543\\of the 8,899,076 weights.};
\end{scope}
\end{tikzpicture}
\caption{Distribution of the certificate over the 82 starting rectangles.
The filters exclude the unshaded cells. Shading measures the number
of positive integer weights used in each remaining cell.}
\label{gridfig}
\end{figure}

Each surviving pair specifies
\(P=[3i/80,3(i+1)/80]\), \(Q=[3j/80,3(j+1)/80]\).
The formal list is \modu{Mid.innerCells}. The equality checked in
\modu{allEightyTwo} compares the complete ordered lists, so passing
a length test alone would not suffice.
\section{Additional bounds for covering a row or column}\label{charges}
\setcounter{equation}{10}
We now work on a closed rectangle \(P\times Q\). Before using the
simultaneous system we need numerical bounds with explicit validity
conditions. We give them in the direction that covers targets in \(G\).
They will be used for columns of the placement.

\subsection{Three bounds on limited sets}\label{limited}
Let \(A\subseteq V(G)\) be \(i\)-limited, \(z=|A|/k\) and
\(Y_A=y(A)/n\). Put \(b_+=3q_1+H_0\).
Reservation and summation of (5) give respectively
\begin{equation}\label{twochoices}
 z\le\frac{i(d-q_0)}{1-q_0},\qquad
 z\le\frac{2(i+2)d}{6-b_+}\quad(b_+<6).
\end{equation}
Indeed \(\sum_{g\in A}B_g/k\le id\) by limitedness. In the opposite
direction \(B_g\ge3-b_+/2-2\alpha_g\), and \(Y_A\le d\).
The first quotient is evaluated at the lower endpoint because
\((d-q)/(1-q)\) decreases with \(q\).

For a third bound we retain the location of the row whose
neighborhood is inspected. This reduces the error at the vertices
that actually belong to \(A\).

\begin{lemma}\label{tickets}
For \(i=3,4,5\) there is a random subset \(C\subseteq A\) with
marginal probability \(\theta\) at every vertex such that, for
\(m_x=|N_G[x]\cap A|\),
\[
 \Pr(x\in N_G[C])\ge \theta m_x-
 \begin{cases} b_0&x\in A,\\ c_0&x\notin A.\end{cases}
\]
One can take the following constants.
\[
\begin{array}{c|ccc}
 i&\theta&b_0&c_0\\ \hline
 3&3/10&1/10&9/20\\
 4&1/4&9/32&81/256\\
 5&1/5&192/625&1024/3125
\end{array}
\]
\end{lemma}

\begin{proof}
For \(i=4,5\), partition \(G[A]\) into stars of order at most \(i\)
and isolated vertices of \(G[A]\), allowing extra edges. Indeed take
a maximal matching, assign each nonisolated unmatched vertex to an
adjacent matched endpoint, and split a matched edge into two stars
if both endpoints receive vertices. Give vertices in a star distinct
labels from \(1,\ldots,i\). Draw one label uniformly and independently
for each star, including singleton stars, and select the vertices with
the drawn labels.

Set \(r=1-1/i\). A set of \(m\) targets is missed with probability at
most \(r^m\), since \(1-j/i\le r^j\) within each star.
The loss \(m/i-1+r^m\) is nondecreasing in \(m\le i\), hence at most
\(r^i\). If \(x\in A\) has a neighbor in \(A\), the inspected set contains
two vertices of one star. Their distinct labels reduce this upper
bound on the miss probability by at least \(i^{-2}r^{m-2}\) relative
to \(r^m\). To see this, use \(1-2/i\) for that pair and use \(r\)
for each remaining vertex, splitting the star if needed for an upper
bound. If \(x\) is isolated in \(G[A]\) the loss is zero. Thus one
may take \(b_0=r^i-i^{-2}r^{i-2}\) and \(c_0=r^i\).

For \(i=3\), the induced graph is a union of paths and cycles. Arrange
each component in path or cyclic order. Split a component of order at
least eight into consecutive blocks of four with a last block of size
four through seven. A shorter component is a single block.
In each block give consecutive vertices the initial entries of the list
\[
 012,\quad345,\quad678,\quad901,\quad234,\quad567,\quad890.
\]
Each entry denotes a three-element subset of the ten digits. For a
\emph{component} of order five use instead
\(058,169,275,386,497\). Draw an independent uniform digit for
each block, selecting every vertex whose entry contains its digit.
Mix this rule equally with the rule obtained by cyclically shifting
all assignments, including block membership, by two positions in
each component.

Every vertex has marginal \(3/10\). Three distinct entries in one
block have union of size at least five, as is seen from the lists.
If the three vertices use at least two blocks the hit probability is
at least \(1-(7/10)^2\). These give the required outside bound
for \(m_x=3\), and smaller values are immediate.
For an inside vertex first inspect a window of three consecutive
positions in cyclic order. In a component of order at least eight
a window inside one block has hit probability \(9/10\). A window
crossing a cut has hit probability at least
\(1-(4/10)(7/10)=72/100\). Of two windows offset by two at most
one crosses a cut. For orders three through seven the minimum
sums of the two window union sizes are given below.
\[
 \begin{array}{c|ccccc}
 \text{order}&3&4&5&6&7\\ \hline
 \text{minimum sum}&18&16&16&17&17
 \end{array}
\]
Thus the mixed probability is at least \(8/10\).
At the end of a path, deleting a position from the window costs at
most \(3/10\) in probability, exactly the loss allowed in the bound.
Orders one and two follow directly from the first entries.
\end{proof}

\formal{The formal sampling lemmas are \modu{thin\_sample} in
\modu{Thinning} and \modu{three\_sample} in \modu{ThreeMix}.
The short lists and the shift are in \modu{ThreePalette} and
\modu{ThreeWindow}.}

Use \eqref{basiccost} with the valid ceiling \(H_0\) in place of
\(\psi_H\), which is justified by (7) for \(b_+<6\).
Lemma~\ref{tickets} gives the expected covered mass divided by \(n\)
at least
\[
 \theta\sum_{g\in A}B_g/k-c_0d+(c_0-b_0)Y_A.
\]
With \(B_g\ge3-b_+/2-2\alpha_g\), it follows that
\begin{equation}\label{choice3}
 \theta(4-2b_+/3)z\le
 \frac{8d-6+b_+}{3}
 +\left[2c_0+\max\{0,10\theta/3+2(b_0-c_0)\}\right]d .
\end{equation}
For each \(i\) an upper bound \(R_i\) may be rounded \emph{up}
from any applicable bound in \eqref{twochoices} or \eqref{choice3}.
The formal version also retains possible gains where a whole closed
neighborhood has already been covered.

\subsection{The local covering inequalities}
For a column \(h\) let \(U_h=V(G)\setminus N_G[A_h]\) as above.
Choose \(3\le j\le6\). Remove groups of targets sharing a dominator
anywhere in \(G\), exhausting each size from \(j\) down through four. If \(n_j=|U_h|\) and \(n_i\) is the number left after
exhausting size \(i+1\), that remainder is \(i\)-limited. By (2) the
total cost of covering \(U_h\) is at most
\[
 \sum_{i=4}^j(n_i-n_{i-1})/i+n_3/3+u/2+kL/6
 \le \frac{|U_h|}{j}+k\left(\frac p2+\frac L6+
                 \sum_{i=3}^{j-1}\frac{R_i}{i(i+1)}\right).
\]
At \(j=3\) this is (2) without deletions. At \(j=2\) just match
pairs and use the defect bound. Now
\(k-x_h\le\gamma_G(U_h)\), \(|U_h|=k+E_h-x_h-\mu_h\).
Define
\[
 c_j=2j-3,\qquad
 s_j=2j-3-(j-1)p_1-2j\left(\ind_{j\ge3}L/6+
                      \sum_{i=3}^{j-1}\frac{R_i}{i(i+1)}\right).
\]
Substitution, keeping \(p\) until the last step, gives
\begin{align}
 S_h+c_jx_h&\ge s_j k+2\xi_h,\notag\\
 2J_h+(c_j-1)x_h&\ge(s_j-1+p_1)k+2\xi_h. \label{rates}
\end{align}
Here \(\xi_h\le\mu_h\). In the second estimate the coefficient
of \(p\) before relaxation is \(-(j-2)\). Thus both estimates hold
with the indicated endpoints. In particular a nonnegative lower
bound \(s\le s_j\) supplies a valid pair. In the certificate the
pair cover is coded by width one. The remaining widths are
\(3,5,7,9\).

\subsection{Reusing the opposite partition estimate}\label{feedback}
For the centers \(C\) in \(G\), let
\[
 t_h=|\{g\in C:h\in R_g^*\}|,\quad
 \tau_h=(t_h-\Delta)_+,\quad I=\sum_h\tau_h/n .
\]
The replacement argument gives \(\tau_h\le K_h\).
For \emph{any} subfamily \(C'\subseteq C\), the number of
memberships after the first \(\Delta\) at column \(h\) is at most
\(\tau_h\). Thus (6) holds with \(I\) in place of \(K\). It is
useful to keep such an inequality in the form
\begin{equation}\label{bill}
 N r'-e z'\le f I+a\eta_C,\qquad e,f,a\ge0 .
\end{equation}
One choice is
\[
 (N,e,f,a)=\big((1+s)q_0-t-p_1,\,1+s,\,s,\,cd\big).
\]
The coefficient \(e\) here multiplies the packing deficit and is
unrelated to the individual line excess \(e_g\). In (7) one can now
use \(\beta(Nr'-e z')\) with
\(\beta f\le2/3,\ \beta a\le 2-q_1-H_0/3\).

A second choice uses a lower bound for the contribution of a repeated
membership. In the opposite direction take a direct inequality of type
\eqref{bill} with coefficients \(N',e',f',a'\). Choose \(\lambda\ge0\)
with \(\lambda e',\lambda f'\le2/3\) and
\(\lambda a'\le2-p_1-L/3\). Define
\[
 T=t+p_1-(d-L)/3,\qquad b=1+L/3+s ,
\quad 0\le m\le\min\{b,(2+p_0+L)/3+(\lambda N')_+\}.
\]
For every packing \(R\) in \(H\) and each \(R^0\subseteq R\),
\begin{equation}\label{secondcharge}
 \sum_{h\in R^0}\left(1+L/3+S_h/k-x_h/(3k)\right)
       +m|R\setminus R^0|\le lT .
\end{equation}
Indeed apply (4) and (7) to \(R\) with overlap zero. Use
\(R\setminus R^0\) for the selected subfamily if \(N'>0\),
and the empty subfamily otherwise. Before this selection the summand
equals \((2+p+L)/3+(4E_h+2J_h)/(3k)\).
On the selected part a deficit costs at most \(\lambda e'J_h/k\).
This proves \eqref{secondcharge}.

For each \(g\in C'\), take \(R=R_g^*\). At each \(h\), put its
first \(\min(\Delta,t'_h)\) memberships in the corresponding
sets \(R^0\). The first term of \eqref{secondcharge} charges each
of them at least \(b-(c+1/3)x_h/k\).
There are \(n(qr'-z')\) memberships. At most \(nI\) of them are
charged just \(m\), and each column load is used at most \(\Delta\)
times in the first term. Summing and dividing by \(n\) therefore gives
\begin{equation}\label{loop}
 (bq_0-T)r'-b z'\le(b-m) I+(c+1/3)d\eta_C .
\end{equation}
The opposite bound used to obtain \(m\) was a direct one. In
particular \eqref{loop} does not use its own conclusion as input.

\formal{The limited-set estimates and local covers enter through
\modu{SampleOffer}, \modu{Coupons} and \modu{MidRates}.
The two forms of \eqref{bill} are justified in \modu{ExactInvoice},
\modu{MidTrade} and \modu{TinyProof2}. The last file also checks
the parameter inequalities for each chosen record.}
\section{Improving a covering bound by sampling}\label{sampling}
The purpose of the extremal parameter is to replace unknown costs of
arbitrary targets by a number whose own extremizer has structure.
We use this structure first for a scalar update and then, in
Section~\ref{coupling}, to retain information that a scalar update discards.

\subsection{Pair incidences and the initial bounds}
Fix one smallest maximizer \(U\) for \(\Psi(G)\). For distinct
\(x,y\in U\) set
\[
 m_{xy}=l^{-1}\sum_{z:\,N_G[z]\cap U=\{x,y\}}y_z,\qquad
 K_*=2-q,\quad K_0=2-q_1,\quad U_0=1-(q_1+H_0)/2 .
\]
For \(C\subseteq U\), \(k\Omega=\sum_{\{x,y\}\subseteq C}m_{xy}\)
with unordered pairs. These masses vanish between distinct auxiliary
components. Write \(d_x^{\rm ext}\) for the sum of \(m_{xy}\) over all
other vertices except the original neighbor of \(x\), if present.
The overlap argument of Proposition~\ref{limits} gives
\begin{align}
 d_x^{\rm ext}&\le K_*+j_x-2\alpha_x
                   &&\text{if \(x\) is isolated in \(G[U]\)},\notag\\
 d_x^{\rm ext}+d_y^{\rm ext}
 &\le\sum_{z\in\{x,y\}}(K_*+j_z-3\alpha_z)
                   &&\text{if \(xy\) is an edge of \(G[U]\)} .\label{external}
\end{align}
The second statement is needed only for the pair as a whole. In fact
\(m_{xy}\ge\alpha_x+\alpha_y\) for an edge, and this mass occurs twice
before removing the edge.

Select each isolated vertex with probability \(1/2\) and take one
uniform endpoint per edge, independently across the choices.
Drop the nonnegative \(Z\) in (4). The expected deduction for
\(2k\Omega\) is bounded by \(\sum_x d_x^{\rm ext}/4\).
The remaining expected contribution to \(k(t+q)\) is at least
\[
 \sum_{x\in U}\left(\frac{K_*}4+\frac34 j_x+
              \left(\frac{\chi_x}{4}-\frac12\right)\alpha_x\right)
 \ge |U|K_*/4 ,
\]
where \(\chi_x=2\) at isolated vertices and \(3\) at endpoints.
Together with reservation for the 2-limited set \(U\), this gives
the initial ceilings
\begin{equation}\label{initial}
 L=\min\left\{\frac{4(t+q_1)}{2-q_1},\frac{2(d-q_0)}{1-q_0}\right\},
\qquad
 H_0=\min\left\{\frac{4(t+p_1)}{2-p_1},\frac{2(d-p_0)}{1-p_0}\right\}.
\end{equation}
The first quotient increases in its argument and the second decreases.
It suffices to round either valid upper bound upwards.

\subsection{An update valid for every realization in a rectangle}
Start with \eqref{bill} and nonnegative \(\beta_0\le\beta\) satisfying
\begin{equation}\label{betacond}
 \beta_0 e\le 2/3,\quad \beta e\le14/15,\quad
 \beta f\le 2/3,\quad \beta a\le 2-q_1-H_0/3 .
\end{equation}
Use (4) and (7), as generalized after \eqref{bill}.
For any \(C'\subseteq C\subseteq U\) they give
\begin{align}
 k[t+q-(d-H_0)/3]\ \ge\
 &\sum_{x\in C}\left(K_*+H_0/3+2j_x-\tfrac43\alpha_x\right)
       -2\sum_{\{x,y\}\subseteq C}m_{xy}\notag\\
 &+\beta\sum_{x\in C'}[N-e(v-|R_x^*|)/l]. \label{sampleprice}
\end{align}
Take all singleton components into \(C\). If \(N>0\) and \(\beta>0\),
include each such vertex in \(C'\) with conditional probability
\(\beta_0/\beta\). Otherwise omit it from \(C'\).
Using \((v-|R_x^*|)/l\le j_x\) and \(\alpha_x\le1-q+j_x\),
the expected contribution of each singleton is at least
\[
 m_1=(2+q_0+H_0)/3+\max\{0,\beta_0 N\}.
\]
In every other component put all selected vertices into \(C'\).
With \(N_0=H_0/3+\beta N\), the contribution per selected vertex,
before subtracting the overlap, is at least
\(K_*+N_0+16j_x/15-4\alpha_x/3\).

Write \(\theta_x=\Pr(x\in C)\). Never choose both ends of any original edge. Choose
coefficients \(\lambda_x\ge0\), equal at the ends of every original edge, with
\(\lambda_x+\lambda_y\ge2\Pr(x,y\in C)\) on other pairs within the component. Then
the expected deduction is at most \(\sum_x\lambda_x d_x^{\rm ext}\). By \eqref{external} the
expected contribution of a nonsingleton component \(A\) is at least
\begin{equation}
 \sum_{x\in A}\left[
 (\theta_x-\lambda_x)K_*+\theta_x N_0+
 (16\theta_x/15-\lambda_x)j_x+
 (\chi_x\lambda_x-4\theta_x/3)\alpha_x\right],
 \label{E}
\end{equation}
where \(\chi_x=2\) for an isolated vertex of \(G[U]\) and
\(\chi_x=3\) for an edge endpoint.
Equal endpoint coefficients justify the use of \eqref{external}. It does not assign a
separate external mass bound to either endpoint.

The joint probability condition matters only for pairs
with positive \(m_{xy}\). Sample distinct auxiliary components
independently. In the table, order means the order of an auxiliary
component, while edge and vertex types refer to the original graph
on that component. Put
\[
 \zeta_x=\chi_x\lambda_x-4\theta_x/3,\qquad
 \varepsilon_x=16\theta_x/15-\lambda_x-\zeta_x .
\]
\begin{center}\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llrrrr@{}}
\toprule
Order & Type & \(\theta_x\)&\(\lambda_x\)&\(\zeta_x\)&\(\varepsilon_x\)\\
\midrule
3 & No edge & \(5/6\)&\(2/3\)&\(2/9\)&0\\
3 & One edge, isolated vertex & 1 &\(7/9\)&\(2/9\)&\(1/15\)\\
3 & One edge, endpoint & \(1/2\)&\(2/9\)&0&\(14/45\)\\
At least 5 & Isolated vertex & \(4/5\)&\(16/25\)&\(16/75\)&0\\
At least 5 & Endpoint & \(1/2\)&\(1/4\)&\(1/12\)&\(1/5\)\\
\bottomrule
\end{tabular}
\end{center}
On three vertices with no original edge, choose all with probability \(1/2\), and
each pair with probability \(1/6\). Every pair then has joint probability \(2/3\).
With one edge choose the isolated vertex and a uniform endpoint. The relevant joint
probability is \(1/2\) and the coefficients sum to one. On larger components choose
original isolated vertices independently with probability \(4/5\) and independently
select one uniform endpoint per edge. Distinct nonadjacent vertices come from
different independent choices, so the inequality on coefficients follows from
\(\theta_x^2+\theta_y^2\ge2\theta_x\theta_y\). Different auxiliary components have
no common pair mass. These laws work without any regularity of the auxiliary graph.

In every row \(\theta_x\ge\lambda_x\). Replace \(K_*\) by \(K_0\) only after subtraction.
By (5), \(j_x,\alpha_x\ge0\) and the last two columns, the last two terms of \eqref{E} sum
to at least \(\zeta_x U_0\), even if \(U_0<0\). The resulting lower bounds per
vertex, averaged over a whole component, are
\[
 \begin{aligned}
 m_3&=\frac13\min\{K_0/2+5N_0/2+2U_0/3,\ 7K_0/9+2N_0+2U_0/9\},\\
 m_5&=\min\{4K_0/25+4N_0/5+16U_0/75,\ K_0/4+N_0/2+U_0/12\}.
 \end{aligned}
\]

\subsection{Combining the three sizes}
Use any rational \(h>0\) and \(0\le v_*\le3h\) satisfying
\[
 h+v_*\le m_1,\qquad 3h+v_*\le3m_3,\qquad
 5h+v_*\le5m_5.
\]
A component of order \(r\) contributes at least \(hr+v_*\).
For \(r\ge5\) this follows from \(r(m_5-h)\ge rv_*/5\).
If the number of components is \(b\), average \eqref{sampleprice}
and apply (1) to obtain
\begin{align*}
 k[t+q-(d-H_0)/3]&\ge h|U|+v_* b\\
 &=h\Psi(G)+v_*u+(3h-v_*)(u-b).
\end{align*}
Since \(u\ge b\), this proves the update
\begin{equation}\label{update}
 \psi_G\le\frac{t+q_1-(d-H_0)/3-v_*p_0}{h}.
\end{equation}
An update need not be best possible. A checked upper bound for the
right side may be intersected with the previous bound. Both
directions use the same input ceilings at the start of a step.

\formal{\modu{MidStart} proves the initialization. The size-three and
large-component estimates are in \modu{RewardThree} and
\modu{RewardFive}. The theorem \modu{update} in \modu{Update} and
\modu{Step.Valid.advance} in \modu{TinyProof2} give \eqref{update}
and its application to a stored choice.}
\section{Simultaneous inequalities from one placement}\label{coupling}
A row can belong to several clean packings \(R_h\), even if the
corresponding columns \(h\) have disjoint closed neighborhoods. Estimating these memberships
separately loses the constraint that they use the same partition.
We next describe how to keep it. Throughout this section the quantities
are divided by \(n=kl\) when they count cells, by \(k\) when they count
rows, and by \(l\) when they count columns, unless a sum is written
explicitly. Section~\ref{coordinates} explains the single scale used
by the certificates.

\subsection{The blocks of the two maximum packings}
Fix maximum packings \(P_G,P_H\). For \(F=G,H\) write
\(B_F=N_F[P_F]\setminus P_F\) and \(W_F=V(F)\setminus N_F[P_F]\).
For \(a,b\in\{P,B,W\}\) put
\(M_{ab}=|D\cap(a_G\times b_H)|/n\), where the letters stand for
these three classes. A star denotes summation over an index.
For \(C=P_G\), write
\[
 (e_G,j_G,\xi_G,\mu_G)=n^{-1}\sum_{g\in P_G}(E_g,J_g,\xi_g,\mu_g),
 \qquad z_G=n^{-1}\sum_{g\in P_G}(v-|R_g^*|).
\]
Use \(K_G,\ell_G,V_G,\eta_G\) for the partition quantities of (3)
and \(\omega_G=\sum_i(|X_i|+\gamma_H(F_i)-l)/n\).
Since there is no overlap within a packing, summing the layer identities
and (3) yields
\begin{align}
 (M_{P*},M_{B*},M_{W*})&=(p-w-e_G+j_G,\ w+2e_G-j_G,\ d-p-e_G),\notag\\
 e_G+j_G+K_G+2\ell_G+V_G+(2-q)\eta_G+2\omega_G&=t+q-p .
 \label{margins}
\end{align}
The second inequality in (3), used first at the true value of
\(\psi_H\), gives the stronger form
\begin{equation}\label{gapline}
 d-M_{P*}-K_G-3V_G+(1-p_1)(H_0-\psi_H)
 \le(1-p+\eta_G)H_0.
\end{equation}
Indeed \(1-p_1\le1-p+\eta_G\). This illustrates the value of retaining
the differences between true parameters and current upper bounds as
coordinates. They need not vanish in a possible graph.

For the centers \(P_G\) define \(T_{Ga}=\sum_{h\in a_H}t_h/n\),
\(I_{Ga}=\sum_{h\in a_H}\tau_h/n\) and
\(b_G=\sum_{h\in P_H}(K_h+L_h)/n\). Thus
\[
 z_G+\xi_G\le j_G,\qquad
 \sum_a T_{Ga}+z_G=w,\qquad T_{Ga}\le M_{Ba}.
\]
The last assertion uses one witness per membership in disjoint
open shells. We use the transposed notation for \(H\), with \(T_{Ha}\)
and \(I_{Ha}\) then indexed by \emph{row} classes in \(G\).

For example, every center \((x,h)\in P_G\times P_H\) must be covered
from its center cross
\(\{x\}\times N_H[h]\ \cup\ N_G[x]\times\{h\}\).
These crosses are disjoint. In addition, at most one of the following
five events can hold at a center pair.
\begin{equation*}
 (x,h)\in D,\quad x\in R_h,\quad h\in R_x^*,\quad
 N_G(x)\cap R_h\ne\varnothing,\quad
 N_H(h)\cap R_x^*\ne\varnothing .
\end{equation*}
A mark at the center excludes the other four events by avoidance.
Within one packing a center and its neighbor cannot both be present.
The two center membership events would leave the center cross empty.
A center membership excludes the opposite neighbor event because
the latter needs a witness in the forbidden region. The two neighbor
events together would forbid both arms and the center. Each shell
vertex belongs to just one block. Summation gives
\begin{equation}\label{five}
 M_{PP}+T_{HP}+T_{HB}+T_{GP}+T_{GB}\le w
       \le M_{PP}+M_{PB}+M_{BP}.
\end{equation}

\subsection{Two reasons a part cannot fail}\label{twocontacts}
Return to arbitrary centers \(C\subseteq V(G)\). Fix a column \(h\).
A part \(\pi_i\) cannot fail at \(h\) if \(h\in X_i\), or if
\(R_h\cap\pi_i\ne\varnothing\). Indeed in the second case some
\(g\in\pi_i\) has \(T_g\subseteq X_i\) covering \(N_H[h]\).
A part contains at most one member of \(R_h\). If \(d_h'\)
counts parts satisfying both conditions, then
\begin{align}
 m_h+c_h+|R_h\cap W_C|&\le b_C+d_h',\notag\\
 b_h+2w_h+|R_h\cap W_C|&\le b_C+K_h+L_h+d_h'. \label{contact}
\end{align}
The second line uses the definitions of \(K_h,L_h\).
The intersection term \(d_h'\) must be included even though both
conditions are being used to exclude the same failure.

\begin{lemma}\label{delete}
For any packing \(A\) in \(H\), simultaneously for the fixed partition,
\[
 \sum_{h\in A}d_h'/n\le
 \omega_C:=\sum_i(|X_i|+\gamma_H(F_i)-l)/n .
\]
\end{lemma}
\begin{proof}
In \(X_i\) delete every \(h\in A\) satisfying both conditions.
For each deleted vertex there is a set \(T_g\subseteq X_i\)
covering \(N_H[h]\) and avoiding \(h\) itself. A different deleted
vertex has its closed neighborhood disjoint from \(N_H[h]\).
Thus each point in \(N_H[h]\) still has a witness after all deletions.
The surviving set covers \(N_H[X_i]\). Adding a minimum cover of
\(F_i\) dominates \(H\). The number deleted from the part is at
most \(|X_i|+\gamma_H(F_i)-l\). Sum over the parts.
\end{proof}

Let \(D'_h=\sum_{g\in C}(|A_h\cap N_G[g]|-1)_+\).
Double counting gives \(\sum_hD'_h=\sum_{g\in C}\xi_g\) and
\(a_h+b_h\le rk+D'_h\). Among centers of \(C\), the \(a_h\)
occupied ones and the \(t_h\) clean memberships are disjoint.
Their closed neighborhoods are covered by \(A_h\), so they miss
\(R_h\). Every other center covers at most one of its members. Thus
\[
 |R_h\cap W_C|\ge(p-r)k-J_h+a_h+t_h .
\]
Substitute these estimates in \eqref{contact} and use \(b_C/k=1-r+\eta_C\).
We obtain
\begin{equation}\label{qline}
 2x_h/k-1-J_h/k+p-r
 \le \eta_C+(K_h-t_h+L_h+D'_h+d_h')/k.
\end{equation}
The left side also equals \(1-p-r+(J_h-2E_h)/k\).
Replacing \(t_h\) by \(\tau_h\) weakens the inequality. When
\(\tau_h>0\), keeping \(t_h=\Delta+\tau_h\) instead cancels
\(\eta_C\) exactly.

For instance, transpose \eqref{qline} and take \(C=P_H\).
For a row class \(a\) put
\[
 C_a=n^{-1}\sum_{g\in a_G}(K_g+L_g),\qquad
 D_a=n^{-1}\sum_{g\in a_G}D'_g .
\]
Split \(t_g\) into \(t_{g0}=t_g-\tau_g\) and \(t_{g1}=\tau_g\).
Record the weighted masses
\[
 Y_{ai}=n^{-1}\sum_{g\in a_G}t_{gi}\alpha_g,\qquad
 J_{ai}=n^{-1}\sum_{g\in a_G}t_{gi} j_g,\qquad i=0,1 .
\]
Multiply the transposed bound by \(\tau_g\) and sum. In particular
\(0\le\tau_g\le t_g\le v\) and
\(\sum_g t_g d'_g\le v n\omega_H\), by applying Lemma~\ref{delete}
once per packing \(R_h\), \(h\in P_H\). As the other costs are
nonnegative after the cancellation, this gives
\begin{equation}\label{later}
 2Y_{a1}\le I_{Ha}+J_{a1}
       +q_1(C_a-I_{Ha}+D_a+\omega_H).
\end{equation}
When summing over all classes we apply the argument to the union.
It uses \(\omega_H\) only once. This is one source of constraints
that are lost when the classes are treated separately.

\formal{See \modu{MidPlane} and \modu{MidSharp} for the block and cross
counts. In \modu{ContactPay} the result \modu{Contact.joint\_delete}
proves the simultaneous deletion bound. The class inequalities, including
\eqref{later}, are assembled in \modu{RebBands}.}

\subsection{A bound for unrestricted double counting}
Lemma~\ref{delete} uses a packing of columns. We will also need a
bound without this restriction. Fix the centers and all parts.
\begin{lemma}\label{anydelete}
For the same counts as in \eqref{contact},
\[
 \frac{1}{n}\sum_h d'_h \le 2\omega_C+\ell .
\]
\end{lemma}
\begin{proof}
Fix a part \(\pi_i\) and order its rows. At a column \(h\in X_i\)
let \(B_h=\pi_i\cap A_h\) be the nonempty set of rows bearing a mark.
If there is a row \(g\in\pi_i\cap R_h\) preceding every member of
\(B_h\), delete \(h\) from \(X_i\). These simultaneous deletions
preserve coverage of \(N_H[X_i]\). Indeed for any point \(z\) in
that set take the first row of the part having a mark in a column
\(h\in N_H[z]\). If \(h\) were deleted, its earlier row \(g\) would
have a mark in \(N_H[z]\), since \(T_g\) covers \(N_H[h]\).
This contradicts the choice of row.

Thus each order deletes at most \(|X_i|+\gamma_H(F_i)-l\) columns.
Use also the reverse order. If this part contributes to \(d'_h\)
and \(|B_h|=1\), the row \(g\) differs from the bearing row by
avoidance. One of the two orders must delete \(h\). If \(|B_h|\ge2\)
charge this occurrence to \(|B_h|-1\). Summed over the parts and
columns the latter costs total exactly \(n\ell\).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\small,>=stealth]
\begin{scope}
\node[anchor=west,text=ink,font=\sffamily\bfseries\small] at (-.08,2.44)
 {A path times an edge};
\draw[rounded corners=4pt,fill=ice,draw=sea!30] (.62,-.46) rectangle (3.78,1.81);
\foreach \x in {1.22,3.15}{\draw[soft,line width=.65pt] (\x,0)--(\x,1.35);}
\foreach \y in {0,.675,1.35}{
 \draw[soft,line width=.65pt] (1.22,\y)--(3.15,\y);
 \foreach \x in {1.22,3.15}{\draw[fill=white,draw=ink,line width=.6pt] (\x,\y) circle (.076);}}
\foreach \x/\y in {1.22/1.35,3.15/0}{\fill[ink] (\x,\y) circle (.115);}
\foreach \x/\y in {1.22/0,3.15/1.35}{
 \draw[sea,line width=1.3pt] (\x,\y) circle (.16);}
\foreach \y/\z in {1.35/g,.675/z,0/w}{\node[text=ink] at (.25,\y) {\(\z\)};}
\node[text=ink] at (1.22,2.03) {\(a\)};
\node[text=ink] at (3.15,2.03) {\(h\)};
\draw[sea,line width=.85pt,->] (1.46,1.48) to[bend left=10] (2.90,1.48);
\draw[sea,line width=.85pt,->] (2.91,-.13) to[bend left=10] (1.47,-.13);
\end{scope}
\begin{scope}[shift={(5.05,0)}]
\node[anchor=west,text=ink,font=\sffamily\bfseries\small] at (0,2.44) {Two possible deletions};
\fill[ink] (.22,1.76) circle (.105);
\node[anchor=west,text=ink]at(.51,1.76){A mark of \(D\)};
\draw[sea,line width=1.3pt] (.22,1.14) circle (.144);
\node[anchor=west,text=ink]at(.51,1.14){A row in the clean packing of this column};
\node[anchor=west,align=left,text=soft] at (0,.16)
 {Column \(h\) can be deleted using the mark in row \(g\).\\[2pt]
  Column \(a\) can be deleted using the mark in row \(w\).\\[2pt]
  One column must remain.};
\end{scope}
\end{tikzpicture}
\caption{The factor two in Lemma~\ref{anydelete} is sharp for general
placements. The arrows point to the two clean memberships.
Each deletion works separately.}\label{sharpfig}
\end{figure}

\paragraph{Why the factor two occurs.}
For this illustration only, take an arbitrary dominating set, without
the density requirement \eqref{ready}. Let \(G\) be the path
\(g,z,w\) and \(H\) the edge \(ah\) in Figure~\ref{sharpfig}.
The marks \((g,a),(w,h)\) dominate the product. For empty \(C\)
one part suffices, centered at \(z\). Its set of used columns is
\(\{a,h\}\), with no failures. The clean packings are
\(R_h=\{g\}, R_a=\{w\}\). Thus each column satisfies both conditions.
Here \(k=l=1,\ \ell=0,\ \omega_C=1\) and \(d'_a+d'_h=2\).
Every packing of columns has size at most one, so both
Lemma~\ref{delete} and Lemma~\ref{anydelete} are tight.

In the transposed partition based on \(P_H\), the left side of
\eqref{qline} reduces to \(2\alpha_x-1-j_x\). Replacing \(t_x\)
by \(\tau_x\) leaves only nonnegative terms on the right.
Write \(I_H=\sum_a I_{Ha}\). For every set of rows \(Z\),
summing over \(Z\), enlarging the cost sums to all rows and using
Lemma~\ref{anydelete} gives
\begin{equation}\label{rent}
 \frac{1}{k}\sum_{x\in Z}(2\alpha_x-1-j_x)_+
 \le K_H-I_H+2\ell_H+\xi_H+2\omega_H+\frac{|Z|}{k}\eta_H .
\end{equation}
This controls many positive parts together. For example \(Z\)
may be the entire extremizer, which need only be 2-limited.

\subsection{The six classes of an extremizer}\label{types}
Fix the same smallest maximizer \(U\) of \(\Psi(G)\) for everything
that follows, and a corresponding maximizer in \(H\). Split \(U\)
into the following classes \(U_i\). Order refers to the auxiliary
component containing the vertex. An edge in the third column means
an edge of the original graph \(G[U]\).
\begin{center}\small\renewcommand{\arraystretch}{1.11}
\begin{tabular}{@{}cllr@{}}
\toprule
\(i\)&Order&Position&\(\chi_i\)\\
\midrule
0 & 1 & Singleton & 2\\
1 & 3 & Any vertex when there is no edge & 2\\
2 & 3 & The isolated vertex when there is an edge & 2\\
3 & 3 & Either endpoint of the edge & 3\\
4 & At least 5 & Isolated vertex & 2\\
5 & At least 5 & Edge endpoint & 3\\
\bottomrule
\end{tabular}
\end{center}
Let \(x=(u-b)/k\), with \(b\) the number of auxiliary components.
For each class put
\[
 (n_i,Y_i,J_i,\Xi_i,F_i^+)
   =\frac1k\sum_{z\in U_i}\left(1,\alpha_z,j_z,\xi_z/l,
                     (2\alpha_z-1-j_z)_+\right).
\]
Here the subscript \(i\) refers to a type, independently of the
indices of partition parts. Write \(s_U=n_0,\ E_s=\sum_{U_0}E_z/n,\ J_s=J_0\).
In this subsection \(U_0\) denotes the singleton set.
If \(\ell_{\rm big}\) is the number of auxiliary components of
order at least five divided by \(k\), (1) and parity give
\[
 \begin{gathered}
 n_3=2n_2,\qquad \ell_{\rm big}=p-x-s_U-n_1/3-n_2,\qquad
 \sum_{i=0}^5 n_i=\psi_G+3x,\\
 n_4\ge\ell_{\rm big},\qquad n_4+n_5\ge5\ell_{\rm big}.
 \end{gathered}
\]
Indeed an odd component cannot consist entirely of matched endpoints
of \(G[U]\). Reservation bounds the coefficient of \(\eta_H\)
in \eqref{rent} for \(Z=U\) by \(2(d-q_0)/(1-q_0)\).

These classes also make the local estimates linear. For example,
\begin{align*}
 \chi_iY_i&\le(2-q_0)n_i+J_i,&
 Y_i+\Xi_i&\le(1-q_0)n_i+J_i,& \Xi_i&\le J_i,\\
 [1-(q_1+H_0)/2]n_i+\Xi_i&\le Y_i+J_i,&
 2Y_i-n_i-J_i&\le F_i^+ .
\end{align*}
The first bound sums \eqref{external}, including both endpoints
of each edge in a single class. The others use \(\xi_z\le\mu_z\),
(5), and the clean packing deficit. Summing \eqref{rates} for rows
with the transposed constants gives
\[
 (s_j-1+q_1)n_i+2\Xi_i\le2J_i+(c_j-1)Y_i.
\]
The use of the same \(Y_i,J_i,\Xi_i\) for all applicable \(j\)
is essential.

\subsection{Three samplings with shared counts}\label{laws}
Use the three choices of \((a,b')\) in the order
\[
 (2/3,2/3),\qquad (5/6,4/5),\qquad (1,1).
\]
Select every singleton. In a component consisting of three type-1
vertices, draw all three with probability \(3a-2\), otherwise draw
a uniform pair. Each vertex is selected with probability \(a\),
and each pair with probability \(2a-1\).
For types 2 and 3 take the isolated vertex and one uniform endpoint.
In larger components take each isolated vertex with probability \(b'\)
and one uniform endpoint per edge. Use independent draws across
these last choices and across components. For each law and each
outcome \(C\), take a partition as in Section~\ref{partition}.
Use bars for expectation within this law and write
\[
 \theta=(1,a,1,1/2,b',1/2),\qquad
 \lambda=(0,2a-1,0,0,(b')^2,1/4).
\]
The zero entries at types 2 and 3 indicate that we count their
overlap separately. Define \(D_{23}\) to be the mass \(y/n\) of rows
outside \(U\) seeing both a type-2 and a type-3 vertex, where seeing
means membership in the closed neighborhood. Define \(A_1\) to be
the mass of rows outside \(U\) seeing exactly one vertex of type 1.
Finally \(A_{1S}\) is the fraction of \(n\) marked in type-1 rows
and singleton columns of the opposite extremizer.

Put
\begin{align*}
 P_*={}&s_U+E_s+J_s-D_{23}+(2a-1)A_1\\
 &+\sum_{i=1}^5\big[(\theta_i-\lambda_i)(2-q_1)n_i+
 (2\theta_i-\lambda_i)J_i+(\chi_i\lambda_i-\theta_i)Y_i\big].
\end{align*}
Then
\begin{equation}\label{samplefull}
 P_*+\bar K+\bar V+2\overline{\ell+\omega_C}
                  +(2-q_1)\bar\eta_C\le t+q_1 .
\end{equation}
To see this, write (3) as an identity for \(t+q\) and average.
The vertex contribution before overlaps is \(1+e_z+j_z\), also
equal to \(2-q+2j_z-\alpha_z\). The only type-2 to type-3
overlaps are selected with probability \(1/2\), costing \(D_{23}\).
Two endpoints in a component of order three are never selected
together. For type 1 the sum of the external upper bounds in
\eqref{external} counts each row seeing two targets twice and
each row counted in \(A_1\) once. The latter rows cause no overlap.
This recovers \((2a-1)A_1\). For larger components use the argument
of \eqref{E}. Now \(\theta_i\ge\lambda_i\) permits the indicated
endpoint substitutions.

The same partitions work for every selection of classes
\(J\subseteq\{0,\ldots,5\}\). Take \(C'=C\cap\bigcup_{i\in J}U_i\).
For each inequality \eqref{bill} with last coefficient denoted by
\(a'\), the clean deficit bound and expectation give
\begin{equation}\label{joint}
 \sum_{i\in J}\theta_i\big[Nn_i-e(J_i-\Xi_i)\big]
             \le f\bar I+a'\bar\eta_C .
\end{equation}
There is no need to couple random draws for different laws.
They use the same placement, the same pair of extremizers and
the same clean packings. In particular their class totals agree.

\formal{The unrestricted deletion argument is \modu{any\_delete}
in \modu{AnyDelete}. See \modu{OptPay} for \eqref{rent},
\modu{RebPlane} for \modu{Cell.Valid}, and \modu{RebLedger}
for \modu{Ledger.Base} and \modu{Ledger.Stage}.}

\subsection{Recovering a cost on a restricted target}\label{mark}
The scalar update also gives a more local conclusion. Use the
assumptions of Section~\ref{sampling}, including \eqref{betacond},
and let \(B\) be any upper bound for the right side of \eqref{update}.
For each row put
\[
 W_x=-(2-q)+H_0/3+2\alpha_x/3+(\beta N-\beta e j_x)_+ .
\]
Then for every target set \(T\subseteq V(G)\) we have
\begin{equation}\label{marked}
 6\gamma_G(T)-2|T|-3u+
       \frac1h\sum_{x\notin N_G[T]}(2\alpha_x+W_x)_+\le k B.
\end{equation}
\begin{proof}
For any \(C\) choose the centers with positive credit in
\eqref{bill}. Equations (3), (4) and the argument of (7) give
\[
 2\sum_{x\in N_G[C]}\alpha_x+\sum_{x\in C}W_x
                  \le k[t+q-(d-H_0)/3].
\]
Equivalently this is the second form of \eqref{basiccost} with
the added credit and the current ceiling.
Now take a smallest maximizer among subsets of \(T\).
By Lemma~\ref{odd} in its restricted form, the proof of
\eqref{update} gives some \(C\subseteq T\) for which the left side
is at least \(h(6\gamma_G(T)-2|T|-3u)+v_*u\).
Indeed the positive credit dominates the credit of any sampled
subfamily and the maximum objective is at least its value at \(T\).
Adjoin to \(C\) every \(x\notin N_G[T]\) with \(2\alpha_x+W_x>0\).
Each such row is newly covered and its own weight is counted
once, even when the added vertices are adjacent. The increase
is at least the sum of these positive parts. Apply the displayed
bound to the enlarged set, divide by \(h\) and relax the endpoints.
\end{proof}
When \(T=V(G)\setminus N_G[A]\), the extra sum is over precisely
the vertices whose entire closed neighborhoods are covered by \(A\).
The clean packing property supplies such vertices. This observation
links a restriction on one failure set to data from the other
direction, including \(A_{1S}\).

\paragraph{A cross estimate obtained from \eqref{marked}.}
We detail the four linearizations used in the family
\modu{MarkBounds}. Use the transposed update, with positive
slope \(h_*\), multiplier \(\beta_*\), coefficients \(N_*,e_*\)
and output ceiling \(B_*\) for \(\psi_H\).
Write \(\phi_y\) for the nonnegative weight of column \(y\)
in the transposed sum in \eqref{marked}, including its divisor
\(h_*\). Denote the singleton columns by \(S_H\), and put
\(E'_s=\sum_{y\in S_H}E_y/n\). Use any \(b_*\ge0\) satisfying
\begin{equation}\label{offer}
 h_*b_*\le (2+3p_0-8p_1+L)/3+\beta_*N_* .
\end{equation}
These parameters belong to the sample and price tables of the
opposite direction. Only an actual checked choice is used.

For a row \(x\), its used columns \(T_x\) lie outside
\(N_H[U_x]\), since \(U_x=V(H)\setminus N_H[T_x]\).
Apply the transposed \eqref{marked} to \(U_x\). By
\(\gamma_H(U_x)\ge l-y_x\), the formula for \(|U_x|\) in
Section~\ref{local} and \(\mu_x\ge\xi_x\), we get
\[
 \sum_{y\in T_x}\phi_y
 \le 2|U_x|+3v+B_*l-6(l-y_x)
 \le 2(y_x+J_x-\xi_x)-(2-q_1-B_*)l.
\]
In particular, with
\[
 \mathcal R=2(Y_1+J_1-\Xi_1)-(2-q_1-B_*)n_1
\]
the sum of \(\phi_y\) over marks in type-1 rows is at most
\(n\mathcal R\). On the other hand
\[
 h_*\phi_y+\frac{8E_y}{3k}\ge
 \frac{2-5p+L}{3}+\beta_*N_*+
             (8/3-\beta_*e_*)J_y/k\ge h_*b_* .
\]
Here one substitutes \(x_y/k=1-p+(J_y-E_y)/k\) in the
transposed definition of \(W\) and uses \(\beta_*e_*\le14/15\).
The last step uses \(3p_0-8p_1\le-5p\).
Summing only over marks in type-1 rows and singleton columns gives
\begin{equation}\label{markcontact}
 h_*b_* A_{1S}\le h_*\mathcal R+\tfrac83 n_1 E'_s.
\end{equation}
Indeed each singleton column is used at most \(kn_1\) times.

The nonlinear term in \eqref{markcontact} admits four useful upper
bounds. First, \(n_1\le3p_1\) by counting components, and
\(n_1\le2(d-q_0)/(1-q_0)\) by reservation. These give two linear
rows. Next, counting the vertices in excess of one per component
gives
\[
 \tfrac23 n_1\le |U|/k-b/k=\psi_G-p+4x,
 \qquad n_1\le\tfrac32(L-p_0)+6x .
\]
If \(E'_s\le E_*\), the last term of \eqref{markcontact} is
therefore at most \(4(L-p_0)E'_s+16E_*x\).
One may take \(E_*=t+p_1\) by (3) applied to the singleton packing.
For the other choice, retain \(4E_y/(3k)\) in the singleton
contribution of Section~\ref{sampling}, using the exact expression
\(x_y/k=1-p+(J_y-E_y)/k\) there. The same calculation that gives
\eqref{update} then gives
\(h_*\psi_H+4E'_s/3\le h_*B_*\).
Hence \(E_*=\tfrac34 h_*(B_*-q_0)\) also works.
All four bounds hold with the same placement and extremizers.

\formal{This is the direct version of the contact estimates in
\modu{RebContact}. The last bound on singleton excess is
\modu{quote\_cap} in \modu{RebPackage}. In \modu{TinyProof3},
\modu{MarkBounds.law2} and \modu{law3} use the first two bounds on
\(n_1\), while \modu{law0} and \modu{law1} use the two choices of
\(E_*\).}

\paragraph{Using the remaining partition costs.}
A second improvement keeps part of the cost in \eqref{rent}.
Under the hypotheses of \eqref{loop}, let \(Z\) be a fixed row set
satisfying
\[
 \lambda a'+\frac{2|Z|}{3k}\le2-p_1-L/3.
\]
For the rates in \eqref{rates}, the value \(T\) in \eqref{loop}
can then be decreased by
\begin{equation}\label{reserved}
 \frac{2}{3k}\sum_{x\in Z}(2\alpha_x-1-j_x)_+ .
\end{equation}
Here are the details of the cost balance. In the derivation of
\eqref{secondcharge} use a packing \(R\) of \(H\) as centers.
For this paragraph take \(K,I,\ell,V,\eta,\omega\) from its
partition and set \(\xi=\sum_{h\in R}\xi_h/n\).
The bound \eqref{rent} still holds with these quantities since
\(q-|R|/l\ge0\) in the transposed \eqref{qline}.
Use the opposite \eqref{bill} with
\(z'\le\sum_{h\in C'}(J_h-\xi_h)/n\), selecting exactly the
positive credits. In (3) after paying for the cover estimate
and this credit the unused amount is at least
\[
 \tfrac23(K-I)+2\ell+2\omega+
                   (2-p_1-L/3-\lambda a')\eta .
\]
Subtract \(2\xi_h/(3k)\) from the credited summand for every
\(h\in R\). This releases \(2\xi/3\) in the normalized sum,
so \eqref{rent} pays for \eqref{reserved}.
The reduced summand is still at least \(m\) since
\(\lambda e'\le2/3\), \(J_h\ge\xi_h\), and \(E_h\ge0\).
It is also at least \(b-(c+1/3)x_h/k\), by the extra \(2\xi_h\)
in \eqref{rates}. Thus the argument with the first \(\Delta\)
memberships goes through unchanged. We use \(Z\) equal to the
singletons or all of \(U\), with upper bounds on their sizes.
A positive part can consequently improve a price determined in
the opposite graph.

\formal{See \modu{priced\_remainder} and \modu{Marked.cost} in
\modu{Restricted}, the cross estimates in \modu{RebContact}, and
\modu{retained\_budget} and \modu{reserved\_invoice} in \modu{OptRebate}.
The size tests for the last improvement are in \modu{TinySeed}.}

\subsection{Two families of center sets}
For each \(h\in P_H\) make the two choices
\[
 C_h^{(1)}=R_h,\qquad C_h^{(2)}=P_G\cup(R_h\cap W_G).
\]
The second union is disjoint. It is an admissible set of centers
even if it fails to be a packing. For each family and each of
\(K,V,\eta_C,\ell,\omega_C,I\), add the partition statistics over
\(h\in P_H\) and divide by \(l\). Denote the results by superscripts
\([1]\) and \([2]\). In particular the divisor is \(l\), even if
\(|P_H|<l\).

For an illustration, at each row \(g\) order the \(t_g\) occurrences
in the first family, using the split \(t_{g0},t_{g1}\) from
Section~\ref{twocontacts}. For each \(a=P,B,W\) put
\[
 B_a^*=\big[N(T_{Ha}-I_{Ha})-eJ_{a0}\big]_+
                         +\big[NI_{Ha}-eJ_{a1}\big]_+ .
\]
We have the following two simultaneous bounds for \eqref{bill}.
\begin{align}
 B_P^*+B_B^*+B_W^*&\le fI^{[1]}+a'\eta^{[1]},\notag\\
 [Nw-eq_1 z_G]_++B_W^*&\le fI^{[2]}+a'\eta^{[2]} .\label{families}
\end{align}
Indeed choose all occurrences in a class and position group
when their displayed contribution is positive. This gives a
subfamily of each center set, so \eqref{bill} can be summed over
the sets. Each deficit is at most the corresponding \(j_g\).
In the second family the \(W\) group is unchanged and the fixed
centers contribute total size \(w\) and deficit \(qz_G\le q_1z_G\).
One may include all or none of them. This proves both lines.
The positive parts give linear consequences by selecting any subset
of the terms.

\subsection{The finite system}\label{coordinates}
Table~\ref{coords} fixes the order of all coordinates. The values
shown are normalized. The vector \(X\) in the check multiplies
each of them by \(n=kl\), including the first entry. This makes every
inequality homogeneous. In particular the entries at 28 and 129
track how far a ceiling can still be lowered.

\begin{table}[htbp]\centering
\caption{Coordinates of \(X/n\) in zero-based order. The last 101 entries
are obtained by transposition, with the same internal order.}\label{coords}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Indices&Quantities in order\\
\midrule
0--3 & \(1,p,q,w\)\\
4--12 & \(M_{ab}\) in row order, with both indices ordered \(P,B,W\)\\
\midrule
13--21 & \(e_G,j_G,K_G,\ell_G,V_G,\eta_G,z_G,\xi_G,\mu_G\)\\
22--27 & \(T_{GP},T_{GB},T_{GW},I_{GW},b_G,\omega_G\)\\
28--32 & \(L-\psi_G,\ x,\ s_U,\ E_s,\ J_s\)\\
33--37 & \(I_{HP},I_{HB},D_P,D_B,D_W\) from the opposite partition\\
38--67 & \(n_i,Y_i,J_i,\Xi_i,F_i^+\) for \(i=0,\ldots,5\)\\
68--71 & \(D_{23},A_1,A_{1S},\ell_{\rm big}\)\\
72--86 & \(\bar K,\bar V,\overline{\ell+\omega_C},\bar\eta_C,\bar I\)
 for each of the three laws of Section~\ref{laws}\\
87--101 & \(Y_{a0},J_{a0},Y_{a1},J_{a1},C_a\) for \(a=P,B,W\)\\
102--113 & \(K,V,\eta_C,\ell,\omega_C,I\) aggregated for family 1, then family 2\\
\midrule
114--214 & Entries 13--113 with \(G,H\) interchanged\\
\bottomrule
\end{tabularx}
\end{table}

We state the precise interface between the graph proof and the
integer check. A \emph{menu} is a finite list of parameter choices in
the two directions with the validity tests of \modu{TinySeed}.
The decoder of \modu{TinyTest} uses the rectangle, ceilings, menu
and an integer index to return two vectors of natural coefficients.
The row indexed by \(c\) is written
\(\mathcal L_c X\le\mathcal R_c X\).
The templates in \modu{TinyRows0} and \modu{TinyRows1} are the
defining list of these pairs. Section~\ref{certificate} explains
their encoding.

\begin{lemma}[Simultaneous system, formal part]\label{system}
Suppose a placement satisfying \eqref{ready} with \(q\le p\)
realizes the stored rectangle and ceilings. There is one vector \(X\in\mathbb Q_{\ge0}^{215}\)
with \(X_0=n>0\), \(X_{28}=n(L-\psi_G)\),
\(X_{129}=n(H_0-\psi_H)\) satisfying every decoded row for every
menu that passes its tests at this state.
\end{lemma}
\begin{proof}
Choose \(P_G,P_H\), both clean families, both extremizers and
the partitions as above, before specifying any multiplier.
The graph construction is \modu{mid\_chart} in \modu{MidChart}.
Its conclusion contains the two gap identities and the simultaneous
estimates in both directions. In \modu{TinyProof1}, \modu{coords}
concatenates the three blocks of Table~\ref{coords} and returns zero
past the final entry. The lemmas \modu{pins0} and \modu{pins1}
identify the entries in each orientation, and \modu{regular} gives
the endpoint conditions.

For example the template \modu{Bounds.r7} says, after division
by the common scale, \(q_0p+p_0q\le w+p_0q_0\). Its difference
is \((p-p_0)(q-q_0)\ge0\). Template \modu{Bounds.r15} gives the
first inequality in~\eqref{five}. The full verification uses the
lemmas \modu{law0}, \modu{law1}, and so on in each family in
\modu{TinyProof1}--\modu{TinyProof3}. They derive each template
from the chart and the indicated parameter conditions. The latter
are provided by \modu{Menu.valid}. The case distinction
\modu{decode\_valid} in \modu{TinyProof3} combines these lemmas
for an arbitrary code. This last result is universally quantified
over the menu and code after the chart has been fixed, as required.
\end{proof}
\section{Finite certificates and their soundness}\label{certificate}
The remaining computation is an infeasibility proof. All its input
inequalities are necessary conditions on a hypothetical placement.
It is harmless if many vectors satisfying them have no realization
by graphs. We need the implication of Lemma~\ref{system} in just one
direction.

\subsection{States and rational arithmetic}
The fixed scale in the data is
\[
 S=78\,643\,200=75\cdot 2^{20},\qquad
 D_0=Sd=58\,589\,184,\qquad T_0=St=18\,481\,152.
\]
A state is a sextuple of natural numbers representing
\((p_0,p_1,q_0,q_1,L,H_0)\) after division by \(S\).
For example \(3S/80=2\,949\,120\). At each root the first four
entries must agree with the indices of the rectangle and the two
ceilings must pass the tests of \eqref{initial}. Cross multiplication
is performed only with positive denominators.

For each direction a parameter table supplies bounds for limited
sets, local rates, references to rates in the opposite table and,
optionally, a proposed scalar update. All applications carry their
own checks. For instance, a proposed bound \(R_3=r/S>0\) used
at group size four can be justified by one of the three bounds of
Section~\ref{limited}. A proposed column rate \(s=s_4'\) then has
to satisfy
\[
 3s+9p_1+4L+2R_3\le15 .
\]
This is exactly the inequality \(s\le s_4\) before scaling.
A missing bound cannot be used at this stage. References across
tables first use the local rates. The feedback calculation of
Section~\ref{feedback} consumes a checked opposite rate. A proposed
update is checked last. This order avoids any circular dependence on
the ceilings being proposed. Only the endpoints and the ceilings
are restricted to multiples of \(1/S\). No such divisibility
assumption is made on the packing ratios of a graph.

\subsection{Rows and packets}
A packet specifies natural multipliers
\(a_c\) for a finite list of rows, possibly with one additional
inequality as described below. Let \(L_i',R_i'\) denote the
resulting sums of the coefficients on the two sides. If
\begin{equation}\label{farkas}
 L_i'\ge R_i'+\ind_{i=0}\qquad(0\le i<215),
\end{equation}
then the rows cannot hold together. Indeed their weighted sum gives
\(0\ge\sum_i (L_i'-R_i')X_i\ge X_0>0\).
This direct implication is all that is needed from linear duality.

\begin{table}[htbp]\centering\small
\caption{The 17 families in the decoder. Counts in the third column
refer to templates before parameter choices and transposition. The
last column counts occurrences with positive multiplier.}\label{rowlist}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rlrrl@{}}
\toprule
Code&Family&Templates&Occurrences&Main quantities\\
\midrule
0&\modu{Bounds}&16&276,658&Rectangle and blocks\\
1&\modu{Basics}&41&1,193,014&Packing partition\\
2&\modu{Wings}&30&431,248&Row classes\\
3&\modu{WingSum}&15&654,262&Unions of classes\\
4&\modu{Accounts}&15&599,854&Two families of centers\\
5&\modu{Census}&27&1,811,977&Extremizer and types\\
6&\modu{Panel}&30&277,331&Local type estimates\\
7&\modu{Law0}&14&638,514&First sampling\\
8&\modu{Law1}&17&480,904&Second sampling\\
9&\modu{Law2}&14&185,575&Third sampling\\
10&\modu{Cost}&13&1,204,158&Local cover rates\\
11&\modu{Cash}&16&32,793&Selected subfamilies\\
12&\modu{LocalRefund}&6&190,776&Singleton improvement\\
13&\modu{GlobalRefund}&6&390,533&Whole-set improvement\\
14&\modu{MarkBounds}&4&167,199&Restricted targets\\
15&\modu{WeightedBands}&14&351,524&Weighted memberships\\
16&\modu{Signs}&2&12,756&Additional one-sided bounds\\
\midrule
&Total&280&8,899,076&267 templates used\\
\bottomrule
\end{tabular}
\end{table}

Each code is a 16-bit word. Its low bit chooses the orientation,
the next five bits choose a family in Table~\ref{rowlist}, the
next four a parameter index and the upper six a template within
the family. Family zero uses the original orientation. The other
families exchange the tables and transpose the coordinate map when
the low bit is set. For a missing parameter, a branch can return
the zero inequality. The proofs are for the actual decoding function,
including its default cases. A packet with weight width \(w'\)
and length \(m\) encodes its rows in a natural number
\[
 \sum_{\nu=0}^{m-1}\big(c_\nu+2^{16}a_\nu\big)\,2^{(16+w')\nu},
 \qquad 0\le c_\nu<2^{16},\quad 0\le a_\nu<2^{w'}.
\]
Thus the least significant word is read first.

\subsection{Why a large integer comparison suffices}
Naively one might try comparing the two sums at a single large
radix. That comparison alone could conceal a deficit in a low
coordinate. The following check rules out both carries and borrows.
Put
\[
 A(b)=\sum_{i=0}^{214}L_i'b^i,\qquad C(b)=\sum_{i=0}^{214}R_i'b^i.
\]
All coefficients are natural numbers. For a packet parameter \(r\)
put \(B=2^{r+1}\) and \(M=\sum_{i=0}^{214}2^r B^i\).
\begin{lemma}\label{radix}
The following tests imply \eqref{farkas}.
\begin{align*}
 A(1)&<2^r,\qquad C(1)+1<2^r,\qquad C(B)<A(B),\\
 z&=A(B)-(C(B)+1)<B^{215},\qquad z\mathbin{\mathrm{AND}} M=0 .
\end{align*}
Here \(\mathrm{AND}\) denotes bitwise conjunction.
\end{lemma}
\begin{proof}
The tests at 1 put every coefficient of \(A\) and \(C+1\) below
\(B/2\). The strict comparison makes the subtraction exact in the
natural numbers. The bound on \(z\) and the mask put all its
base-\(B\) digits below \(B/2\) as well. Consequently
\(C(B)+1+z=A(B)\) adds without a carry in any digit. Uniqueness
of the base-\(B\) representation gives the coefficient inequalities,
including the extra unit in the constant digit.
\end{proof}
For example at \(B=16\), \(A(b)=1+2b,\ C(b)=2+b\) satisfy
\(A(16)>C(16)\). Here \(z=14\) has its high bit set in the
units digit and the test fails, as it must.

\formal{The integer functions \modu{accepts} and \modu{mask} are in
\modu{TinySeed}. The results \modu{low}, \modu{ordered} and
\modu{sound} in \modu{TinyProof1} prove the digit argument for
arbitrary finite lists of terms, allowing repeated coordinates.}

\subsection{Transitions and the cover of the domain}\label{steps}
For a fixed rectangle use the following rules. Each operation
using a menu tests it at the current, pre-update state.
\begin{description}[style=nextline,leftmargin=1.2em,font=\sffamily\bfseries\color{ink}]
\item[Advance.]
Apply the proposed scalar updates from \eqref{update} in both
directions. Keep the smaller of the proposed and old upper bound
in each direction having a proposal.
\item[Tighten.]
To reduce a ceiling by \(a/S\), where \(a\) is a positive integer,
temporarily add the inequality
\[
             S X_i\le a X_0,\qquad i=28\ \text{or}\ 129 .
\]
The packet now includes an explicit multiplier of this extra row.
If it passes Lemma~\ref{radix}, the temporary inequality is
impossible. Hence the gap exceeds \(a/S\), so reducing the
ceiling by that amount is safe. A zero amount simply leaves the
ceiling unchanged. Both reductions refer to the same input state.
If a graph exists the proposed decreases cannot exceed the stored
ceilings, since the true parameters are nonnegative.
\item[Finish.]
A packet passes without an additional inequality. The state
has no realization, by Lemma~\ref{system} and \eqref{farkas}.
\item[Stop.]
A direct contradiction holds. Specifically \(q_0>p_1\), one of
\eqref{window2} fails even at the favorable endpoints, or
\(L<p_0\) or \(H_0<q_0\). The last tests use \(\Psi\ge\rho\).
\end{description}
A nonterminal sequence can be continued in another file only if all
six entries of the resulting state agree. At a split, bisect an
interval at its exact midpoint, keep the other interval and check
fresh ceilings for both children. The two closed halves cover the
parent, including the common endpoint. Each child may use a different
sequence of inequalities. The constructors \modu{finalStep},
\modu{relay} and \modu{split} in \modu{TinyChain} implement precisely
the terminal, continuation and branching operations. Induction on
these constructors proves that a state so excluded cannot be
realized. This is \modu{Blocked.sound} in \modu{TinySound}.
\section{The exclusion and a worked rectangle}\label{examples}

\subsection{One complete route}
Consider cell \((3,0)\). The intervals are \(P=[9/80,12/80]\)
and \(Q=[0,3/80]\). The lower endpoint zero is retained although
the packing of a nonempty graph is nonempty. With the scale \(S\),
the four endpoint numerators are \(8\,847\,360\), \(11\,796\,480\),
\(0\) and \(2\,949\,120\). No bisection is required. The following
are the ceiling numerators in the route
\modu{rV745R03\_00K0} in \modu{V745R03\_00S0000}.
\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrr@{}}
\toprule
State&\(SL\)&\(SH_0\)\\
\midrule
Initial&43,679,536&65,465,151\\
After first advance&39,939,679&49,923,317\\
After second advance&31,065,754&47,382,400\\
After third advance&29,256,963&42,219,865\\
After fourth advance&26,260,130&40,991,585\\
\bottomrule
\end{tabular}
\end{center}

The terminal packet has 105 terms, weight width 109 and \(r=117\)
in Lemma~\ref{radix}. Its first two codes are \(0\) and \(3072\),
so the corresponding rows are \(p_0X_0\le X_1\) and
\(X_2\le q_1X_0\), each multiplied by the common scale \(S\)
before the application of the packet weights. Their respective
weights are
\[
 16033794798598505545859072,\qquad
 10908916694229110510059520 .
\]
Summing the whole packet by individual coordinates gives
\[
 \begin{aligned}
 A(1)&=59275277082292866358961512775434592,\\
 C(1)&=43878259251176579041725284700681128,\\
 L'_0-R'_0&=1267650600228267394089667133440,\\
 \min_{0\le i<215}(L'_i-R'_i)&=1267650547179020125513501900800.
 \end{aligned}
\]
The minimum occurs at coordinate 44. In this example every
coordinate difference is positive, although only coordinate zero
requires strictness. The file \modu{example.json} records
all differences. Appendix~\ref{packet} prints the codes and weights. In particular the
positivity can be checked without using the radix encoding.

\subsection{Completeness of the calculation}
\begin{proposition}[Finite verification]\label{calc}
Every one of the 82 rectangles of Section~\ref{grid}, with the
initial ceilings, is excluded by the rules of Section~\ref{steps}.
\end{proposition}
\begin{proof}
The proof objects in the companion archive give the following
finite calculation. For each listed pair start at its four prescribed
endpoints with the certified initial ceilings. Check all sequences
and bisections by reduction of the Boolean tests in
\modu{TinyTest} and \modu{TinyChain}. Join the proofs with equal
intermediate states and combine the two subproofs at every split.
This gives one \modu{Won} proof per pair. The formal calculation
\modu{allEightyTwo} in \modu{V745Complete} proves that these
proofs cover precisely the required list, using the literal equality
with \modu{Mid.innerCells}.

For clarity, the calculation has 1,620 splits of the first interval
and 1,622 of the second. Thus the number of terminal rectangles is
\(82+1620+1622=3324\). Their greatest depth is ten. Of the terminal
rectangles 100 are excluded by the endpoint tests, and 3,224 by a
direct packet. There are 12,856 scalar updates and 44,011 tightening
steps. These use 42,701 nonzero first-coordinate cuts and 42,575
nonzero second-coordinate cuts. The other 2,746 cuts have zero
amount. In total the check uses
\[
 42\,701+42\,575+3\,224=88\,500
\]
nonempty packets and \(2(12\,856+44\,011+3\,224)=120\,182\)
parameter tables. The check is on every packet and state transition.
These totals are included to help compare independent readings
of the certificate.

The files named \modu{V745R} followed by the cell indices and a
suffix \modu{S} with digits contain 16,673 sequences in 3,152 files.
Of these sequences 13,349 end in a continuation and the others
in a contradiction. Another 122 modules assemble the sequences and
branches. For example, cell \((9,9)\) alone has 380 splits,
381 terminal rectangles and 14,066 nonempty packets. All the
individual branch proofs use the same soundness argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
If the strict bound failed, Lemma~\ref{normal} would give a
placement satisfying \eqref{ready}, possibly on different graphs.
Order the factors by packing ratio. Proposition~\ref{limits} and
the filters of Section~\ref{grid} place the two ratios in a starting
rectangle. Section~\ref{sampling} supplies valid initial ceilings,
so the placement realizes its initial state. Lemma~\ref{system}
applies to each state that the placement realizes.
By Section~\ref{steps} at least one child at every split and the
output of every valid update must then be realized. This contradicts
Proposition~\ref{calc}. The initial supposition allowed equality,
so the conclusion is strict.
\end{proof}

\formal{The transfer through normalization and either order of the
factors is \modu{transfer\_745} in \modu{MidRound}. The final
implication is \modu{conclude} in \modu{TinyClaim}. The theorem
\modu{Viz75.domination\_strict\_149\_200} applies it to
\modu{allEightyTwo} with the two vertex types independent.}
\section{Verification and scope of the result}\label{verification}
\subsection{The theorem to inspect}
The module \modu{Viz75.V745Complete} ends with three statements
(see Appendix~\ref{statements} for the two strict forms). The first is a strict inequality in natural numbers.
The second uses natural-number division to state the integer bound.
The third, \modu{domination\_sets\_149\_200}, avoids the notation
for a domination number altogether. In ordinary language it says the
following.
\begin{quote}\small
Suppose every dominating subset of \(G\) has at least \(a\)
vertices and every dominating subset of \(H\) has at least \(b\).
If \(D\) is any subset of vertex pairs such that every pair belongs
to \(D\) or is adjacent in exactly one coordinate to a member of
\(D\) while equal in the other, then \(149ab<200|D|\).
Both vertex sets are finite and nonempty.
\end{quote}
For the forward implication use \(a\le\gamma(G)\),
\(b\le\gamma(H)\) and \(\gamma(G\cart H)\le |D|\).
For the converse choose the two minima and a minimum product
dominating set. This gives a direct way to check that the statement
has the intended quantifiers.

A separate short file, \modu{V745Sets}, expands the three minima as
infima of sets of natural cardinalities. It also expands product
adjacency and identifies the condition for strictness as nonemptiness
of both factors. Its proof uses the set version above. The role
of this file is to expose the definitions and the empty-graph
boundary, independently of the notation inside the development.

\subsection{Reading the companion}
The Lean~4 project and integer certificates are archived at
\href{https://doi.org/10.5281/zenodo.25296489}{doi:10.5281/zenodo.25296489}.
We used Lean 4.36.0 \cite{lean}.
The pinned Mathlib \cite{mathlib} revision is
\modu{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.
The main theorem uses 3,519 local modules. The additional set
formulation is downstream of that proof.
\begin{enumerate}[leftmargin=1.8em]
\item Inspect the last declarations of \modu{V745Complete}, then
\modu{TinyClaim} and \modu{MidRound}. Follow \modu{MidNormalize}
for the passage from an arbitrary counterexample to \eqref{ready}.
\item For the soundness of a complete exclusion read
\modu{TinySound}, then \modu{TinyProof3} for the proofs of the
menu and transition rules. The digit test is isolated at the
beginning of \modu{TinyProof1}.
\item For the graph content start with \modu{MidChart}. Its
components lead to the block counts, the extremizers, and the
simultaneous partition arguments. The offline index \modu{rows.html}
identifies each template by its family and number, its two
coefficient expressions, and its Lean proof location.
\item For an example of the finite data recall cell \((3,0)\)
in Section~\ref{examples} and Appendix~\ref{packet}.
The integer reader \modu{reader/check\_cells.py} checks parameter
inequalities, transitions, coverage and weighted sums directly from
the Lean sources. The wrapper \modu{verify\_review.py} checks file
integrity and, when given \modu{--replay}, calls that same reader. Appendix~\ref{statements} gives both commands.
\end{enumerate}
The auxiliary reader treats the graph inequalities as input.
The Lean development proves those inequalities. The optimizer,
floating-point tolerances, data generator, independent arithmetic
reader and reported totals are all dispensable for replay of the
Lean proof. In particular only the integer certificates survive
from the numerical search.

\paragraph{Finding the multipliers.}
For a fixed rectangle the inequalities are homogeneous. In searching
for a bound on a gap one can normalize \(X_0=1\) and minimize the
corresponding coordinate. Our search used rescaled rows, a small
perturbation of the objective and dual solutions from a simplex
solver. We converted positive candidate multipliers back to the
integer row scales, multiplied by powers of two and rounded. A
trial with fewer rows could reduce the file size. In each case we
kept the trial only if the required coefficient signs were verified
over the integers. A numerical report of infeasibility on its own
cannot exclude a state.

\subsection{Local verification by the author}
The author reports the following local results, which have not been
independently reproduced. Leck 0.3.7 returned \modu{ACCEPTED}
and \modu{verified} for both \modu{domination\_strict\_149\_200}
and \modu{domination\_explicit\_iff}. Their only reported axioms
are \modu{Classical.choice}, \modu{Quot.sound} and \modu{propext}.
Both inspections used the named local declarations without an external
expected statement. Compare their types with Theorem~\ref{main}.
The checks do not certify the prose or establish novelty. This
preprint has not undergone peer review.

\section*{Attribution and use of AI}
The work adapts the covering defects, partition and replacement
counts, reservation, clean packings, local covering arguments,
sampling, rectangle reduction, padding and certificate strategy
of Wu and Peng \cite{wp}. Their manuscript and \LaTeX{} source
are copyright 2026 Peiwei Wu and Qian Peng and licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying files retain the notice for their MIT-licensed
verification software. The changes here include the treatment of
a smallest maximizer, the odd-component estimates, the coupling of
repeated memberships and simultaneous families, the 215-coordinate
system, the integer certificates for this threshold and their Lean
realization. No endorsement by the cited authors is implied.

Ke Yu chose the problem and the target bound, arranged the
computational resources and directed the verification and writing.
AI systems working through Codex contributed extensively to the
mathematical arguments, including the derivation and testing of
inequalities. They also constructed proofs, programmed the search,
formalized the result in Lean, implemented verification tools and
drafted the manuscript. The search used linear programming with
HiGHS \cite{highs}. The author takes responsibility for the work.
The accompanying research record describes the division of labor.
This preprint makes no claim of priority or optimality.
\Needspace{18\baselineskip}
\section*{Identifying the proof files}
The \href{https://doi.org/10.5281/zenodo.25296489}{Zenodo archive
(doi:10.5281/zenodo.25296489)} contains the full
Lean development, the certificate reader and a searchable index of
the inequalities. Inside the v1 ZIP, the proof project is
\modu{lean/Domination149of200-Lean4.zip}. To compare two copies of
the mathematical proof independently of ZIP timestamps or
compression, the arithmetic reader computes the second digest
below. Each digest uses SHA-256.

\begingroup
\small
\newcommand{\checksum}[2]{\par\medskip\noindent{\sffamily\bfseries\color{sea}#1}\par\nobreak
\noindent\texttt{#2}\par}
\checksum{Main theorem file, Viz75/V745Complete.lean}{adf1ce652f82d1862988ec8e6cc9749e27038e189769b8d9d987e03fd3cd767d}
\checksum{Ordered source map, all 3,519 modules}{48616120e03e425a6ca022ac9fac059b76d0d9448cba7e414d52f28aefbf85e6}
\checksum{Uncompressed coefficient audit, summary.json}{31f593e4eb8fcc6606908b53a4387316aae1f895c8b01611797bcae171014b6f}
\checksum{Worked certificate, example.json}{0acd6a45e9a545edfddce595762ee08ecab42efcc418955086034ae48a1fd586}
\endgroup

\medskip\noindent
For the source map, sort the module basenames by code point,
omitting the directory and the \modu{.lean} extension. For each
write the basename, one space, the lowercase hexadecimal SHA-256
of the original file bytes, and one line feed. Hash the concatenation
of the UTF-8 lines. The separate set formulation and the project
configuration are recorded individually in the package.
The identifiers establish file identity. Mathematical correctness
depends on checking the actual terms.

\clearpage
\appendix
\section{Formal statements and proof files}\label{statements}
Here are the signatures from \modu{Viz75/V745Complete.lean}, in the
namespace \modu{Viz75}. We reproduce the binders and conclusions,
omitting the proof terms. The second statement describes domination
by membership and adjacency alone.
\par\medskip
\begingroup\ttfamily\fontsize{10.1}{13}\selectfont
\setlength{\parskip}{7pt}
\noindent\mbox{theorem~domination\_strict\_149\_200}\\
\noindent\mbox{~~~~\{V~W~:~Type*\}~[Fintype~V]~[Fintype~W]~[Nonempty~V]~[Nonempty~W]}\\
\noindent\mbox{~~~~(G~:~SimpleGraph~V)~(H~:~SimpleGraph~W)~:}\\
\noindent\mbox{~~~~149*gamma~G*gamma~H~$<$~200*gamma~(G.boxProd~H)}\par
\noindent\mbox{theorem~domination\_sets\_149\_200}\\
\noindent\mbox{~~~~\{V~W~:~Type*\}~[Fintype~V]~[Fintype~W]~[Nonempty~V]~[Nonempty~W]}\\
\noindent\mbox{~~~~(G~:~SimpleGraph~V)~(H~:~SimpleGraph~W)}\\
\noindent\mbox{~~~~\{a~b~:~$\mathbb{N}$\}}\\
\noindent\mbox{~~~~(ha~:~$\forall$~S~:~Finset~V,~($\forall$~x,~$\exists$~s~$\in$~S,~s~=~x~$\vee$~G.Adj~s~x)~$\to$~a~$\le$~S.card)}\\
\noindent\mbox{~~~~(hb~:~$\forall$~T~:~Finset~W,~($\forall$~y,~$\exists$~t~$\in$~T,~t~=~y~$\vee$~H.Adj~t~y)~$\to$~b~$\le$~T.card)}\\
\noindent\mbox{~~~~(D~:~Finset~(V~$\times$~W))}\\
\noindent\mbox{~~~~(hd~:~$\forall$~x~y,~$\exists$~z~$\in$~D,~z~=~(x,y)~$\vee$~(G.Adj~z.1~x~$\wedge$~z.2~=~y)~$\vee$}\\
\noindent\mbox{~~~~~~(H.Adj~z.2~y~$\wedge$~z.1~=~x))~:}\\
\noindent\mbox{~~~~149~*~a~*~b~$<$~200~*~D.card}\par
\endgroup
\subsection*{Locating the inequalities}
Extract \modu{Ke-Yu-Vizing-149-200-v1.zip} from
\href{https://zenodo.org/records/25296489}{Zenodo record 25296489}.
All paths below start in \modu{domination-149-200/}. The v1 suffix
identifies the unchanged proof archive. The copy of the paper inside
that ZIP is the first preprint. This revision changes the exposition
and references, with the same mathematical proof.

Open \modu{reader/rows.html} offline. It displays both sides of
each of the 280 templates in Table~\ref{rowlist}, together with the
location of its derivation. For the literal coefficient expressions,
see \modu{Viz75/TinyRows0.lean} and \modu{Viz75/TinyRows1.lean}
in the inner ZIP. A monomial \(a b^i\) represents the contribution
\(aX_i\). The reader expands these expressions one coordinate at
a time. The corresponding proof locations refer to the same project.
\subsection*{Replaying the arithmetic}
With Python 3.10 or later, run the first command for cell \((3,0)\)
or the second for the archive and all 82 cells.
\begingroup\fontsize{9.5}{12}\selectfont
\begin{verbatim}
python3 -I -B -S reader/check_cells.py lean/Domination149of200-Lean4.zip --cell 3 0
python3 -I -B -S verify_review.py --replay
\end{verbatim}
\endgroup
The two commands use the same arithmetic reader. The first starts
from the given cell. The second also checks file digests and the
aggregate counts. Neither command checks graph theory. For that
step, the inner ZIP supplies all Lean sources, \modu{lakefile.toml},
\modu{lean-toolchain} and \modu{lake-manifest.json}. The additional
file \modu{lean/V745Sets.lean} uses the second signature above.

\clearpage
\section{Terminal packet for cell \texorpdfstring{\((3,0)\)}{(3,0)}}\label{packet}
Use the endpoints and final ceilings of Section~\ref{examples}.
Read down the left pair of columns and then the right pair.
For each decimal code \(c\), multiply its row by the indicated
integer \(a_c\). The sum of the left sides minus the sum of the
right sides has a positive coefficient at each of the 215 coordinates.
\par\medskip
\begingroup
\centering
\setlength{\tabcolsep}{3.4pt}
\ttfamily\fontsize{9.5}{10.2}\selectfont
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rr@{\hspace{24pt}}rr@{}}
\toprule
\textsf{\bfseries Code}&\textsf{\bfseries Weight}&\textsf{\bfseries Code}&\textsf{\bfseries Weight}\\
\midrule
0&16033794798598505545859072&10243&6884927322489570261339025178624\\
3072&10908916694229110510059520&11267&90014601652139265622016\\
10240&61219212272254176&13315&4294166408273127322750063476736\\
11264&3264200295587748354929241096192&19459&10973100508225610756705837121536\\
3074&711054707875952713531392&24579&1243882151473950043923644678144\\
5122&358928882468791010748927066505216&32771&10172896066831541397371005960192\\
11266&10563705496791248422305792&36867&24631863574648070340608\\
13314&5582815196223687139192603672576&37891&77824599637691755134976\\
19458&185576802859875411790452989362176&5125&125459839857236\\
23554&129355062698765319143424&15365&125459839857236\\
24578&11440546667059770798867709165568&2055&1384041316604245820620201263104\\
34818&10295560683584891499537581998080&7175&1384041316604246102095177973760\\
36866&3515862161954350819180544&11271&284467806225199\\
37890&9051391821698663987544064&4105&102481911520609\\
25604&102481911520609&5129&512409557603043\\
2054&1291419048982508759069761732608&8201&204963823041217\\
4102&23768448754279357573058527232&10249&204963823041217\\
7174&1291419048982508759069761732608&14345&512409557603043\\
10246&23768448754279357573058527232&11&429571863486273457034330701299712\\
11270&307445734561826&2059&182321175092992167070112765968384\\
2056&204963823041217&4107&229749600977681916898421797552128\\
5128&409927646082434&5131&11655885227609463731976029601792\\
6152&1267650600228229401496703205376&8203&1621935024201608206765313228800\\
10248&204963823041217&12299&4913324998121452195545088\\
14344&512409557603043&17419&14211098491194352\\
10&123039166241980188383803122647040&19467&4882633225105003360813056\\
2058&1901475900342344102245054808064&20491&2981022841230905766313984\\
4106&1267650600228229401496703205376&4109&633825300114114700748351602688\\
6154&19197514798884114173800575139840&9229&171220659812290656172427595218944\\
8202&22591702862944584543152933699584&11277&698116290333612215107584\\
10250&13808551837812398407630951809024&24589&153231284111608786578466825830400\\
12298&2216529237624655037071360&29709&171220659812290692201224614182912\\
16394&16119010928195056697344&3087&1119375758902434463744\\
19466&3706899470265623580246016&5135&268650182136584273920\\
20490&888589155669606066552832&11279&2686501821365842608128\\
12&8059505464097528348672&3089&25970401723863437148160\\
14&1267650600228229401496703205376&5137&86388905624787079921664\\
3086&1119375758902434463744&9233&442017266927135797280768\\
5134&268650182136584273920&11281&50382046871599135588352\\
16&2535301200456458802993406410752&12305&82314251137851798323200\\
3088&13100484680227995254784&3091&4029752732048764174336\\
5136&43489182146002262425600&13331&537300364273168547840\\
3090&4029752732048764174336&33&409927646082434\\
13330&537300364273168547840&3093&1111650479213190571884544\\
4116&8059505464097528348672&2133&2816004500918667982143488\\
6164&1410437539420399034433536&4181&1851658823978405494521856\\
3156&1049191508720902960316416&5205&2783429592864172200165376\\
5204&423155712438632460582912&6229&203986986235060128055296\\
6228&76463683484408759713792&6293&1148073623844862210080768\\
3100&141781998&11541&4933281638930298437632\\
5123&5161714787804322044579351101440&8791&775587871759180\\
6147&911123868914039882325755428864&29&288901678903954\\
8195&6338253001141147139424911360&&\\
\bottomrule
\end{tabular*}\par
\endgroup

\smallskip
\begingroup
\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{vizing}
V.\,G. Vizing.
The Cartesian product of graphs.
\emph{Vy\v{c}isl. Sistemy} \textbf{9} (1963), 30--43.
Also, Some unsolved problems in graph theory.
\emph{Uspehi Mat. Nauk} \textbf{23} (1968), 117--134.

\bibitem{cs}
W.\,E. Clark and S. Suen.
\href{https://www.combinatorics.org/Volume_7/PDF/v7i1n4.pdf}{An inequality related to Vizing's conjecture}.
\emph{Electron. J. Combin.} \textbf{7} (2000), Note~4.

\bibitem{steiner}
R. Steiner. A constant-factor step towards Vizing's conjecture.
Preprint (2026). \href{https://arxiv.org/abs/2606.14414}{arXiv:2606.14414}.

\bibitem{ak}
M. Aliabadi and E. Krop. A \(2/3\) bound for Vizing's conjecture.
Preprint (2026). \href{https://arxiv.org/abs/2607.01109v3}{arXiv:2607.01109v3}.

\bibitem{uyar}
A. Uyar.
\href{https://www.aliuyar.dev/math/vizing-conjecture-domination-product/}{A universal \(1397/2000\) domination bound for Cartesian products of graphs}.
Preprint and certificates (2026).
\href{https://doi.org/10.5281/zenodo.24852112}{doi:10.5281/zenodo.24852112}.

\bibitem{wp}
P. Wu and Q. Peng.
A domination bound above \(7/10\) for Cartesian products of graphs.
Preprint, version 1.1.0, 11 December 2026. With accompanying
verification software.
\href{https://doi.org/10.5281/zenodo.25073823}{doi:10.5281/zenodo.25073823}.

\bibitem{wpnew}
P. Wu and Q. Peng.
A seventy-three hundredths domination bound for Cartesian products of graphs.
Preprint, version 3.2.0, 16 December 2026.
\href{https://doi.org/10.5281/zenodo.25285945}{doi:10.5281/zenodo.25285945}.

\bibitem{lean}
L. de Moura and S. Ullrich.
\href{https://lean-lang.org/papers/lean4.pdf}{The Lean 4 theorem prover and programming language}.
In \emph{Automated Deduction, CADE 28} (2021).

\bibitem{mathlib}
The mathlib Community. The Lean mathematical library.
\href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}.
Source repository at
\href{https://github.com/leanprover-community/mathlib4}{leanprover-community/mathlib4}.

\bibitem{highs}
Q. Huangfu and J.\,A.\,J. Hall.
Parallelizing the dual revised simplex method.
\emph{Math. Program. Comput.} \textbf{10} (2018), 119--142.
\href{https://doi.org/10.1007/s12532-017-0130-5}{doi:10.1007/s12532-017-0130-5}.
Software at \href{https://highs.dev/}{highs.dev}.
\end{thebibliography}
\endgroup
\end{document}